\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[american]{babel}
\usepackage{lmodern}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm,mathrsfs,enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,pagebackref=true,
 urlcolor=blue,bookmarksnumbered=true,bookmarksopen=true,
 bookmarksopenlevel=2,bookmarksdepth=2,pdfpagemode=UseOutlines,
 pdfstartview=FitH]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\g}{\mathfrak g}
\newcommand{\z}{\mathfrak z}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\grad}{\nabla_{\!H}}
\newcommand{\rgrad}{\nabla_{\!H}^{R}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ind}{\chi}

\hypersetup{pdftitle={Dimension-free heat semigroup gradient estimates and functional inequalities on generalized H-type groups},pdfauthor={Sheng-Chen Mao and Ye Zhang}}
\title{\Large\bfseries Dimension-free heat semigroup gradient estimates and functional inequalities on generalized H-type groups}
\author{Sheng-Chen Mao \and Ye Zhang}
\date{}
\begin{document}
\maketitle
\noindent\textbf{Abstract.}
We establish horizontal gradient estimates for the heat semigroup $P_t=e^{tL/2}$ on generalized H-type groups, uniformly in both layer dimensions and the spectrum of the defining operator $A$. On normalized H-type groups, the optimal gradient, Poincar\'e, and logarithmic Sobolev constants exceed their Gaussian values by quantities of sharp order $m/d$, where $d$ and $m$ are the layer dimensions. For general $A$, the corresponding excesses for the quadratic gradient and Poincar\'e constants are of sharp order $m\|A\|_{\op}^2/\Tr(A^2)$. We also determine the optimal universal reverse Poincar\'e coefficient $11/4$ and the sharp vertical logarithmic derivative bound $2\pi/(t\|A\|_{\op})$ for the heat kernel. Our method combines matrix representations based on Clifford projections and commutator identities with a Gaussian mixture representation. In particular, we obtain dimension-free two-sided $L^p$ estimates for the full horizontal Riesz transform, $1<p<\infty$, removing the dependence on the second-layer dimension in Barbas's estimates.

\smallskip


\section{Introduction}

We study horizontal heat semigroup estimates on generalized
H-type groups, with particular attention to uniformity and
the dependence of the optimal constants on the geometry.
Our results concern both functional inequalities for the heat
kernel measure and the boundedness of horizontal Riesz transforms.

\subsection{Main results}

Let $G$ be a Carnot group with sub-Laplacian $L$, horizontal gradient
$\grad$, and heat semigroup $P_t=e^{tL/2}$. In contrast to the
Euclidean case, $\grad$ need not commute with $P_t$. We consider
the H.-Q. Li inequality
\begin{equation}\label{int1}
 |\grad P_tf|\le K P_t(|\grad f|),\qquad t>0,
\end{equation}
and its quadratic analogue. The first estimate implies a
logarithmic Sobolev inequality for the heat kernel measure
with horizontal energy, whereas the second implies a Poincar\'e
inequality and is relevant to Riesz transform estimates for $p>2$
(cf.\ Coulhon and Duong~\cite[Conjecture~1.1]{CD03}). We seek
constants uniform over groups of unbounded layer dimensions.

The groups considered here are generalized H-type groups in
the sense of Barilari and Rizzi~\cite[Definition~8]{BR18}.
Their structure operators satisfy $J_z^2=-|z|^2A^2$ for every
second-layer vector $z$, where $A$ is a nonzero symmetric
nonnegative operator on the first layer (see
Definition~\ref{dgh} and \eqref{clrel}). They include H-type
groups and non-isotropic Heisenberg groups, as well as their
products with Euclidean factors. We allow both layer dimensions
$d,m$ and the spectrum of $A$ to vary, including its kernel.

One motivation for \eqref{int1} comes from the logarithmic
Sobolev theory of Gross~\cite{Gro75}.
On the three-dimensional Heisenberg group, Driver and
Melcher~\cite{DM05} established gradient estimates with an $L^p$
average for $p>1$, and Li~\cite{Li06} proved \eqref{int1};
see also Bakry, Baudoin, Bonnefont, and Chafa\"i~\cite{BBBC08}.
Melcher~\cite{Mel08} extended the $p>1$ estimates to left
invariant hypoelliptic operators on Lie groups. On H-type groups,
\eqref{int1} was proved by Eldredge~\cite{Eld10} and Hu and
Li~\cite{HL10}. Using products and quotients, Zhang obtained
\eqref{int1} on several classes of step-two groups, including
generalized H-type groups with positive definite $A$; see
\cite[Section~7.4]{Zha23}. Mao and Zhang~\cite{MZ25} obtained
the estimate under a weighted measure contraction assumption.
More generally, Stefani~\cite[Theorem~5.18(i)]{Stef22} proved a
quadratic gradient estimate on arbitrary Carnot groups with a
group-dependent constant, and Baudoin and Yang~\cite[Theorem~E
and Corollary~8.13(c)]{BY26} proved \eqref{int1} with a constant
depending only on the homogeneous dimension.

For each fixed $m$, the stability results of
\cite{Zha23} combine with the orthogonal decomposition
into irreducible Clifford modules to bound the first-power
constant independently of the first-layer dimension and
the spectrum of $A$. This argument does not, however,
control the dependence on $m$. Gordina and Luo obtained
dimension-independent logarithmic Sobolev inequalities on
non-isotropic Heisenberg groups in \cite{GL22}, and on certain
Heisenberg-like groups with varying $m$ in
\cite[Section~4.4]{GL24}. See also the tensorization and
projection results of Baudoin, Gordina, and Sarkar~\cite{BGS26}.
In these Heisenberg-like examples the structure matrices
commute (see \cite[Section~4.4]{GL24} and
\cite[Section~4]{BGS26}). In contrast, on each positive
spectral block of a generalized H-type group with $m>1$,
the Clifford operators associated with orthogonal central
directions anticommute. We address uniformity in both
dimensions for this latter structure.

In Theorem~\ref{tgrad} we prove the gradient estimates
\eqref{ge1} and \eqref{ge2} with absolute constants $K_*$
and $23$, without further restrictions on $A$. The
corresponding logarithmic Sobolev and Poincar\'e inequalities
have coefficients $2K_*^2t$ and $23t$. Moreover, using the
sharp result of Baudoin and Bonnefont~\cite[Corollary~2.7]{BB16},
we determine the optimal reverse Poincar\'e coefficient
$1+2m/r_m$ for the class with prescribed $m$, where $r_m$
is the dimension of an irreducible real Clifford module.
The universal maximum is $11/4$; see \eqref{rev}.

Beyond uniform boundedness, we quantify convergence of the
optimal forward constants to their Euclidean values.
By Theorem~\ref{topt}, for normalized H-type groups ($A=I$)
each of $K_1(G)$, $C_2(G)$, $C_P(G)$, and $C_{\mathrm{LS}}(G)$
exceeds $1$ by a quantity comparable to $m/d$, uniformly in
$(d,m)$.
For general $A$, the quadratic gradient and Poincar\'e excesses
are of sharp order $m/d_A$, where
$d_A=\Tr(A^2)/\|A\|_{\op}^2$ is the stable rank in
\eqref{deff}. Thus the total horizontal dimension alone need not
control convergence to $1$, as we show by examples in
Section~\ref{stra}.

The central derivative estimate involves a different
spectral parameter. In Theorem~\ref{tvert} we identify
$2\pi/(t\|A\|_{\op})$ as the optimal Lipschitz constant of
$\log p_t(x,\cdot)$ for each fixed $x$. It is also the
threshold for directional exponential moments and the
logarithmic rate of decay in the central variable.

The quadratic gradient estimate also has an application
to Riesz transforms on Haar measure. For dimension-independent
bounds on the classical and quaternionic Heisenberg groups, see
Coulhon, M\"uller, and Zienkiewicz~\cite{CMZ96} and
Zhu~\cite{Zhu03}, respectively. Lust-Piquard~\cite{LP04}
obtained bounds independent of the first-layer dimension
on a class including H-type groups. On H-type groups,
Barbas~\cite{Bar10} proved two-sided vector estimates with
factors $C_pe^{0.45m}$ and $C_p^{-1}e^{-0.45m}$.
In Theorem~\ref{tRie} we remove the dependence on $m$,
establishing \eqref{rie} on the generalized class for
$1<p<\infty$ with constants depending only on $p$.
The new range is $p>2$. For $1<p\le2$, uniform bounds
hold on all stratified groups by \cite[Corollary~1.3]{MWZ26},
whereas for each $p>2$ they fail along a sequence with
horizontal dimension five and increasing step; see
\cite[Theorem~1.4]{MWZ26}.

\subsection{Method and comparison}

Earlier proofs on H-type groups rely on pointwise heat kernel
estimates, integral representations, or coercive inequalities;
see \cite{Eld09,Eld10,HL10,Li10,IKZ11,HZ10} and, for related
estimates and asymptotics, \cite{Qia10,LZ19,BC18,LZ25}.
The approaches in \cite{MZ25,BY26} are based on weighted
measure contraction and Li--Yau inequalities, respectively.
Here we exploit the algebraic structure of the horizontal
fields to construct two matrix representations of $\grad P_tf$.

The spectral decomposition of $A$ in
\cite[Section~3.2]{BR18}, combined with the product and
quotient constructions of
\cite[Theorems~2, 7, 8 and Section~7.4]{Zha23},
reduces the geometry to normalized H-type groups.
For the non-isotropic Heisenberg groups, and more generally
for the commuting structure matrices in the step-two examples
of \cite[Section~4]{BGS26}, one can reduce the positive
spectral spaces to two-dimensional invariant planes.
Such a reduction is unavailable for a pair of anticommuting,
invertible Clifford operators, so we work with entire
Clifford modules. For related logarithmic Sobolev inequalities on infinite-dimensional
reduced Heisenberg groups, see \cite{GL26}; for uniform
geometric estimates on generalized H-type groups with
positive definite $A$, see Bi and Li~\cite{BL26}.

For the first representation we use the projection $T$ onto
the Clifford images of the radial direction, which already
appears in Eldredge~\cite[Lemma~3.15]{Eld10}. On a normalized block with
$d>m+1$, the complementary projection $S$ in \eqref{proj}
annihilates the horizontal gradient of the heat kernel.
Its divergence cancels that of the matrix $I-2T$, yielding
the divergence-free matrix $B$ in \eqref{bmat} with
$B\grad p_1=\rgrad p_1$ (see \eqref{bdiv}).
Thus integration by parts represents $\grad P_1f(e)$ as an
integral involving only $\grad f$, with no zeroth-order term.
The operator norm of $B$ controls the first-power estimate,
while the norm of the average of $BB^*$ controls the
quadratic estimate.
For $d=m+1$, the Clifford classification reduces the first-power
estimate to three fixed groups.

For the quadratic estimate we need to combine the factors
differently: tensorization produces their largest gradient
constant and does not capture the stable rank. Instead,
the commutator identity \eqref{comm} on the product leads
to the matrix $B$ in \eqref{bcom}, with denominator
$\Tr(A^2)$. To estimate the average of $BB^*$, we extend
the Fisher identity of Baudoin and Bonnefont~\cite{BB16}
to the quadratic weight $|x|^2$ and bound the resulting
entropy covariance using a Gaussian mixture for the full
conditional central distribution. See Jurek~\cite{Jur03}
and Pitman and Yor~\cite{PY03} for related hyperbolic
characteristic functions. All spectral factors contribute to the trace in the denominator,
while the operator norm is governed by the largest eigenvalue
of $A$. This accounts for the ratio $m/d_A$. To obtain matching
lower bounds, we adapt the polynomial in
\cite[Proposition~4.1]{Eld10} to include all central directions.

The same mixture contains a radial exponential convolution
factor, which we use to establish all three assertions of
Theorem~\ref{tvert}.
For normalized H-type groups, the decay rate agrees with the
asymptotics in \cite{Eld09,BC18,Zha21}. In \eqref{vert} we determine the sharp global coefficient,
refining the group-dependent vertical bound in \cite{Eld09}
and making the spectral dependence explicit.
The forward logarithmic Sobolev inequality here uses only
horizontal energy and no defective term. For different
functional inequalities, see the Brownian bridge gradient
of Bonnefont, Chafa\"i, and Herry~\cite{BCH20}, the
quasi curvature-dimension condition of Milman~\cite{Mil21},
and the sharp defective inequalities of Antonelli, Calzi,
and Gordina~\cite{ACG24}.

For $p>2$ we appeal to the criterion of Chen, Duong, Li,
and Yan~\cite[Theorem~1]{CDLY26}, which answers the question
posed by Coulhon and Duong~\cite[Conjecture~1.1]{CD03}
on complete Riemannian manifolds.
Unlike approaches requiring further heat kernel regularity
or curvature-dimension conditions (cf.\ \cite{ACDH04,BG13,BG17}),
the criterion requires only the same-time quadratic gradient
estimate. After verifying the required differential identities on closed
horizontal energy forms, we apply the scalar Poisson semigroup
argument. For $1<p\le2$, we use the stratified-group
estimates of \cite{MWZ26} and the local differential criteria
of \cite{CJLL26,BHV26}; see also \cite{Ouh26}.

\subsection{Notation and outline}

We use $e$ for the group identity and $dg$ for Haar measure,
identify a finite-dimensional real inner product space with its dual,
and write $\|B\|_{\op}$ for the operator norm of a linear map $B$.
The notation $U\lesssim V$ means $U\le CV$ with an absolute constant
unless a dependence is specified by a subscript; $U\sim V$ means
the two corresponding inequalities. Constants may change from line
to line. Unless otherwise stated, all functions are real-valued.
For $1<p<\infty$, we write $p'=p/(p-1)$. By $C_b^\infty$
we mean the bounded smooth functions, not necessarily with
bounded derivatives.

In Section~\ref{sset} we define the groups, heat semigroups,
and optimal constants and state the theorems.
In Section~\ref{spre} we present the spectral reduction,
kernel formulas, and approximation results.
In Section~\ref{sblk} we prove the horizontal gradient estimates.
In Section~\ref{stra} we deduce the functional inequalities,
establish the sharp orders of the optimal constants, and prove
the central derivative estimate.
In Section~\ref{srz} we prove the Riesz transform bounds.

\section{Definitions and main theorems}\label{sset}

We specify the sub-Riemannian structure and the heat semigroup
convention, then state the horizontal gradient and functional
inequalities, the results on their optimal constants, and the
central derivative and Riesz transform estimates.

\subsection{Generalized H-type groups and heat semigroups}

We describe the group law and the horizontal differential
that determine all the operators in the main results.
Let $V$ and $\z$ be finite-dimensional real inner product spaces,
$d=\dim V$ and $m=\dim\z\ge1$. A skew-symmetric bilinear bracket
$[\,\cdot,\cdot\,]:V\times V\to\z$ defines a nilpotent Lie
algebra $\g=V\oplus\z$ of step at most two, with
$[V,\z]=[\z,\z]=0$. We define
$J_z\in\mathfrak{so}(V)$ by
\begin{equation}\label{Jdef}
 \langle J_zx,y\rangle=\langle z,[x,y]\rangle,\qquad z\in\z,\quad x,y\in V.
\end{equation}

\begin{definition}\label{dgh}
As in Barilari and Rizzi~\cite[Definition~8]{BR18}, we call $\g$
a generalized H-type algebra
if there exists a nonzero symmetric nonnegative operator $A$ on $V$
such that
\begin{equation}\label{clrel}
 J_zJ_w+J_wJ_z=-2\langle z,w\rangle A^2,\qquad z,w\in\z .
\end{equation}
The sign convention for $J_z$ in \eqref{Jdef} is opposite to
that in \cite{BR18}; the relation \eqref{clrel} is unaffected.
The associated simply connected Lie group $G$, with the left-invariant
horizontal metric induced by $V$, is a generalized H-type group.
When $A=I$, we call it a normalized H-type group.
\end{definition}

By \eqref{clrel}, $J_z^2=-|z|^2A^2$. If $z$ is
orthogonal to $[V,V]$, then $J_z=0$ and, as $A\ne0$, also
$z=0$. Consequently $[V,V]=\z$, so $G$ is a two-step Carnot
group. The identity $|J_zx|^2=|z|^2|Ax|^2$ identifies its
full center with $\ker A\oplus\z$. Thus $m$ is the dimension
of the second layer, which need not be the full center. The homogeneous dimension is $Q=d+2m$.
For any unit vector $u$ in $\z$, the operator
$A=(-J_u^2)^{1/2}$ is determined by the bracket and the inner
products. The case $A=I$ is Kaplan's H-type condition~\cite{Kap80}.
For $m=1$, the rotation-plane decomposition of $J_u$ identifies
$G$ with a non-isotropic Heisenberg group (see \cite{GL22})
times a Euclidean factor.

We use the orthogonal spectral decomposition
$V=V_0\oplus V_1\oplus\cdots\oplus V_\ell$ of $A$, where
$V_0=\ker A$ and $A|_{V_i}=\lambda_i I$ for distinct positive
eigenvalues $\lambda_i$, $1\le i\le\ell$. Write $d_i=\dim V_i$
for $0\le i\le\ell$.

In exponential coordinates we identify $G$ with $V\times\z$ and use the
product
\begin{equation}\label{gprod}
 (x,z)(y,w)=(x+y,z+w+\tfrac12[x,y]).
\end{equation}
Haar measure $dg$ is Lebesgue measure in these coordinates.
For $v\in V$, denote by $X_v$ its left-invariant field, and
write $X_j=X_{e_j}$ for an orthonormal basis $(e_j)_{j=1}^d$.
Our convention is
\begin{equation}\label{heat}
 L=\sum_{j=1}^d X_j^2,\qquad P_t=e^{tL/2},\qquad
 \grad f=(X_1f,\ldots,X_df),\qquad \mu_t=p_t\,dg.
\end{equation}
Here $p_t$ is the heat kernel at the identity $e$, so
$P_tf(e)=\int f\,d\mu_t$. By hypoellipticity and the heat kernel bounds in \cite{VSC92},
$p_t$ is smooth and strictly positive.
The right-invariant counterpart of $\grad$ is denoted by $\rgrad$.
We indicate the group in $L,P_t,p_t,\mu_t$ when needed.

The Euclidean tensor $v\otimes w$ acts by
$(v\otimes w)u=v\langle w,u\rangle$. For a probability measure $\mu$,
write
\[
 \mu(f)=\int f\,d\mu,\qquad
 \Var_\mu(f)=\mu(f^2)-\mu(f)^2,\qquad
 \Ent_\mu(h)=\mu(h\log h)-\mu(h)\log\mu(h)
\]
for $h\ge0$, with $0\log0=0$.
For $t>0$, let $(\E_t,\D(\E_t))$ be the closure in $L^2(\mu_t)$
of the horizontal form
\begin{equation}\label{form0}
 \E_t^0(f,f)=\int|\grad f|^2\,d\mu_t,\qquad f\in C_c^\infty(G).
\end{equation}
In Lemma~\ref{lform} we verify closability. Heat averages of
nonnegative functions are understood in the extended sense.

\subsection{Uniform gradient and optimal functional inequalities}

We begin with uniform gradient and functional inequalities,
then consider their optimal constants relative to the Euclidean
values. Only three particular groups are needed in defining
the uniform first-power constant.
For $m\in\{1,3,7\}$, let $G_m^\circ$ be a
normalized H-type group with horizontal dimension $m+1$ and
second-layer dimension $m$. Such groups are unique up to an isometric
Lie group isomorphism preserving the two layers; see Section~\ref{spre}.
Denote by $\kappa_m$ the optimal constant in \eqref{int1} on
$C_c^\infty(G_m^\circ)$. By \cite[Theorem~2.4]{Eld10},
$\kappa_m<\infty$, and we set
\begin{equation}\label{Kstar}
 K_*=\max\{13,\kappa_1,\kappa_3,\kappa_7\}.
\end{equation}

\begin{theorem}\label{tgrad}
Let $G$ be a finite-dimensional generalized H-type group.
For every $t>0$ and $f\in C_b^\infty(G)$,
\begin{align}
 |\grad P_tf|&\le K_*P_t(|\grad f|),\label{ge1}\\
 |\grad P_tf|^2&\le23P_t(|\grad f|^2).\label{ge2}
\end{align}
Moreover, for every $f\in\D(\E_t)$,
\begin{align}
 \Ent_{\mu_t}(f^2)&\le2K_*^2t\,\E_t(f,f),\label{lsi}\\
 \Var_{\mu_t}(f)&\le23t\,\E_t(f,f).\label{poin}
\end{align}
These constants are independent of both layer dimensions,
the spectrum and multiplicities of $A$, and $\dim\ker A$.
\end{theorem}

For the reverse Poincar\'e estimate we denote the dimension
of an irreducible real $\Cl_{0,m}$ module by $r_m$ and set
$c_m=1+2m/r_m$.

\begin{corollary}\label{cfunc}
Let $G$ be as in Theorem~\ref{tgrad} and $t>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $f\in C_b^\infty(G)$ and $1\le p\le\infty$,
\[
 |\grad P_tf|\le K_p\bigl(P_t(|\grad f|^p)\bigr)^{1/p},
 \qquad K_p=
 \begin{cases}
 K_*,&1\le p<2,\\
 \sqrt{23},&2\le p\le\infty.
 \end{cases}
\]
At $p=\infty$, the right-hand side means $\sqrt{23}\|\grad f\|_\infty$.
\item For every bounded Borel function $f$,
\begin{equation}\label{rev}
 |\grad P_tf|^2\le\frac{c_m}{t}\bigl(P_t(f^2)-(P_tf)^2\bigr),
 \qquad c_m\le\frac{11}{4}.
\end{equation}
The coefficient $c_m$ is optimal over the generalized H-type class
with fixed second-layer dimension $m$, and $11/4$ is the optimal
universal coefficient.
\item Let $I\subset\R$ be an open interval and $\Phi\in C^2(I)$
satisfy $\Phi''>0$ and $1/\Phi''$ concave. For bounded smooth $f$
with bounded horizontal gradient and range contained in a compact
subinterval of $I$,
\begin{equation}\label{phi}
 P_t(\Phi(f))-\Phi(P_tf)
 \le \frac{K_*^2t}{2}P_t\bigl(\Phi''(f)|\grad f|^2\bigr).
\end{equation}
\item If $F\in\D(\E_t)$ and $|\grad F|\le1$ almost everywhere, then
\begin{equation}\label{conc}
 \mu_t\{F-\mu_t(F)\ge r\}\le e^{-r^2/(2K_*^2t)},\qquad r>0 .
\end{equation}
\end{enumerate}
\end{corollary}

Optimality in \eqref{rev} is a class assertion, not an
assertion for each group with that $m$. No optimality is
claimed for the coefficient $23$ in \eqref{ge2}.

To quantify the role of the spectrum, we denote the
least gradient coefficients by $K_1(G)$ and $C_2(G)$ in
\begin{equation}\label{opgr}
 |\grad P_tf|\le K_1(G)P_t(|\grad f|),\qquad
 |\grad P_tf|^2\le C_2(G)P_t(|\grad f|^2),
\end{equation}
for all $t>0$ and $f\in C_c^\infty(G)$. Denote by $C_P(G)$ and
$C_{\mathrm{LS}}(G)$ the least constants, over $t>0$ and $f\in\D(\E_t)$, in
\begin{equation}\label{opt0}
 \Var_{\mu_t}(f)\le C_P(G)t\,\E_t(f,f),\qquad
 \Ent_{\mu_t}(f^2)\le2C_{\mathrm{LS}}(G)t\,\E_t(f,f).
\end{equation}
The Euclidean values of the four constants are $1$.
With the spectral decomposition above, write
$\lambda_*=\max_{1\le i\le\ell}\lambda_i=\|A\|_{\op}$,
$d_{\min}=\min_{1\le i\le\ell}d_i$, and set
\begin{equation}\label{deff}
 d_A=\frac{\Tr(A^2)}{\lambda_*^2},\qquad b_A=\frac32d_A+2 .
\end{equation}
Zero eigenvalues do not contribute to $d_A$. Each positive
eigenspace is a real Clifford module, so by
\eqref{orth} and \eqref{crit} we have
$m+1\le d_{\min}\le d_A\le d$ and $m/d_A\le m/r_m\le7/8$.
In particular, $b_A-m>0$.

\begin{theorem}\label{topt}
For every generalized H-type group,
\begin{align}
 K_1(G)^2\ge C_2(G)&\ge 1+\frac{4m}{b_A-m},\label{glo}\\
 C_{\mathrm{LS}}(G)\ge C_P(G)&\ge 1+\frac{m}{b_A-m}.\label{flo}
\end{align}
Moreover,
\begin{equation}\label{cup}
 C_P(G)\le C_2(G)\le 1+28\frac{m}{d_A}-4\left(\frac{m}{d_A}\right)^2.
\end{equation}
Consequently,
\begin{equation}\label{eff}
 C_2(G)-1\sim C_P(G)-1\sim\frac{m}{d_A}
\end{equation}
with absolute comparison constants. For the other two constants,
$C=K_1(G)$ and $C_{\mathrm{LS}}(G)$,
\begin{equation}\label{spec}
 c\,\frac{m}{d_A}\le C-1\le C'\,\frac{m}{d_{\min}},
\end{equation}
where $c,C'>0$ are absolute. In particular, if $A=I$, all four
constants have the same sharp order:
\begin{equation}\label{asym}
 K_1(G)-1\sim C_2(G)-1\sim C_P(G)-1
 \sim C_{\mathrm{LS}}(G)-1\sim\frac{m}{d},
\end{equation}
uniformly over all permissible $(d,m)$ and all normalized real Clifford
modules. For $A=I$ and $d>m+1$, more precisely,
\begin{align}
 K_1(G)&\le1+\frac{2m}{d-m-1},\label{dup1}\\
 C_2(G)&\le1+\frac{4m(d-1)}{d(d-m-1)}.\label{dup2}
\end{align}
\end{theorem}

For normalized H-type groups, all four constants tend to
$1$ as $d\to\infty$, even for varying $m$, since Clifford
periodicity implies $m\le1+2\log_2d$. For arbitrary $A$,
\eqref{eff} characterizes convergence of $C_2(G)$ and
$C_P(G)$ to $1$ by $m/d_A\to0$, while \eqref{spec} supplies
the sufficient condition $m/d_{\min}\to0$ for the other two.
The examples in Section~\ref{stra} show why a condition on
$d$ alone is inadequate.

\subsection{Vertical derivatives and Riesz transforms}

We turn to the central derivative of the heat kernel and
the horizontal Riesz transform. The former depends on
the largest eigenvalue $\lambda_*$ rather than the
layer dimensions. For $t>0$ we write
$\beta_t=2\pi/(t\lambda_*)$.

\begin{theorem}\label{tvert}
Let $G$ be a generalized H-type group. For every $t>0$ and $x\in V$,
\begin{equation}\label{vert}
 \sup_{z\in\z}|\nabla_z\log p_t(x,z)|
 =\lim_{|z|\to\infty}\frac{-\log p_t(x,z)}{|z|}=\beta_t,
\end{equation}
where $\nabla_z$ is taken with respect to the inner product on $\z$.
Moreover, for each $x\in V$, $\beta\in\R$ and unit vector $u\in\z$,
\begin{equation}\label{vmom}
 \int_{\z}e^{\beta\langle u,z\rangle}p_t(x,z)\,dz<\infty
 \quad\Longleftrightarrow\quad |\beta|<\beta_t.
\end{equation}
\end{theorem}

The assertion in \eqref{vert} concerns the supremum of
the derivative norm and the logarithmic decay rate, not
the attainment of the supremum or convergence of the
derivative itself. Integration of $\nabla_z\log p_t$
along line segments yields
\begin{equation}\label{vrat}
 e^{-\beta_t|w|}\le\frac{p_t(x,z+w)}{p_t(x,z)}
 \le e^{\beta_t|w|}\qquad(x\in V,\ z,w\in\z).
\end{equation}
Since central directions commute with all translations, differentiation
and translation of the heat convolution yield
\begin{equation}\label{vsg}
 \begin{gathered}
 |\nabla_z P_tf|\le \beta_t P_t(|f|),\qquad f\text{ bounded Borel},\\
 P_tf(g\cdot(0,w))\le e^{\beta_t|w|}P_tf(g),\qquad
 f\ge0\text{ bounded Borel}.
 \end{gathered}
\end{equation}
By testing with nonnegative smooth functions supported near points
where $|\nabla_z\log p_t|$ approaches its supremum in \eqref{vert},
we see that the coefficient $\beta_t$ in \eqref{vsg} is also sharp.

For the Riesz transform we work with Haar measure and put
\begin{equation}\label{rdef}
 \mathcal L_G=-L,\qquad \mathcal R_G=\grad\mathcal L_G^{-1/2},
\end{equation}
defined on $L^2(G)$ by polar decomposition.

\begin{theorem}\label{tRie}
Let $G$ be a finite-dimensional generalized H-type group.
For every $1<p<\infty$, there is $N_p$ depending only on $p$ such that,
for every real or complex $f\in L^p(G)$,
\begin{equation}\label{rie}
 N_{p'}^{-1}\|f\|_{L^p(G)}
 \le\left\|\left(\sum_{j=1}^d|X_j\mathcal L_G^{-1/2}f|^2\right)^{1/2}
             \right\|_{L^p(G)}
 \le N_p\|f\|_{L^p(G)}.
\end{equation}
In particular, the constants in \eqref{rie} are independent of both
layer dimensions and of the spectrum and multiplicities of $A$.
\end{theorem}

In \eqref{rie} we estimate the norm of the full vector
$\mathcal R_G f$ in \eqref{rdef}, not the component norms separately.
The inequalities hold first on $L^2(G)\cap L^p(G)$ and then
for the bounded extension to $L^p(G)$. For $p=2$ the transform
is an isometry.

\section{Geometric and semigroup preliminaries}\label{spre}

The horizontal estimates will use normalized H-type groups,
their products, and the quotient onto $G$. We first describe
this reduction, then collect the heat kernel and approximation
properties needed for the integral representations.

\subsection{Clifford modules and spectral decomposition}

As in \cite[Section~3.2]{BR18}, the spectral spaces of $A$
are invariant under the structure operators: by \eqref{clrel},
each $J_z$ commutes with $A=(-J_z^2)^{1/2}/|z|$ for $z\ne0$,
and hence with its spectral projections. On each $V_i$,
$i\ge1$, the operators $\lambda_i^{-1}J_z|_{V_i}$ satisfy
\eqref{clrel} with $A=I$. We denote the corresponding normalized
H-type group by $G_i$. The brackets between distinct spectral
spaces vanish by \eqref{Jdef}.

For an orthonormal basis $(u_\alpha)_{\alpha=1}^m$ of $\z$, write
$J_\alpha=J_{u_\alpha}$, $z_\alpha=\langle z,u_\alpha\rangle$,
and $Z_\alpha=\partial_{z_\alpha}$. By skew-adjointness and \eqref{clrel},
\begin{equation}\label{orth}
 \langle J_\alpha x,J_\beta x\rangle
 =\delta_{\alpha\beta}|Ax|^2,\qquad
 \langle J_\alpha x,x\rangle=0 .
\end{equation}
In particular, on a normalized block, $x,J_1x,\ldots,J_mx$
are pairwise orthogonal and have the same norm for $x\ne0$.
This implies $d\ge m+1$.

The classification of real Clifford algebras imposes stronger
restrictions on the dimensions. Writing $m=8a+s$, $0\le s\le7$, we have
\begin{equation}\label{cdim}
 r_m=16^a r_s,\qquad
 (r_0,\ldots,r_7)=(1,2,4,4,8,8,8,8);
\end{equation}
see \cite[Chapter~I, Sections~4--5]{LM89}.
Every finite-dimensional orthogonal $\Cl_{0,m}$ module is an
orthogonal sum of irreducibles of dimension $r_m$, since the
orthogonal complement of an invariant subspace remains invariant
by skew-adjointness of each $J_\alpha$.
There is one algebraic irreducible type unless $s=3$ or $7$, in which
cases there are two. The two irreducible types yield isometric groups:
a reflection $O$ of $\z$ reverses the sign of the Clifford volume
element and exchanges the two simple modules. After twisting the
center action by $O$, an intertwiner may be chosen orthogonal by
polar decomposition, say $U$ with
$UJ_z^-U^{-1}=J_{Oz}^+$. By \eqref{Jdef},
\[
 [Ux,Uy]_+=O[x,y]_-
\]
and hence $(x,z)\mapsto(Ux,Oz)$ is an isometric Lie group
isomorphism. This argument does not identify mixed modules with a
single algebraic type over a fixed center action; the estimates
below apply to such modules directly.

The dimension formula \eqref{cdim} implies
\begin{equation}\label{crit}
 \begin{gathered}
 r_m=m+1\ \Longleftrightarrow\ m\in\{1,3,7\},\qquad
 r_m>2m+1\quad (m\ge9),\\
 r_m\ge2^{(m-1)/2},\qquad
 \frac{m}{r_m}\le\frac78\quad(m\ge1).
 \end{gathered}
\end{equation}
For the second assertion in \eqref{crit}, it suffices to check
$9\le m\le16$ and then use the recurrence $r_{m+8}=16r_m$. The last two assertions follow from the table \eqref{cdim}
and the same recurrence;
the maximum of $m/r_m$ occurs at $m=7$. Consequently, on every
normalized block, $d$ is a positive multiple of $r_m$, so the
case $d=m+1$ consists of the three groups used in \eqref{Kstar}.

Multiplying all operators $J_z$ (and hence $A$) by a common
positive scalar $c$ yields an isometric horizontal structure
via $(x,z)\mapsto(x,cz)$. Thus the horizontal constants are
unchanged under a common rescaling of the spectrum.

Since $J_z$ vanishes on $V_0$ and the bracket on $V_i$
is $\lambda_i$ times the bracket of $G_i$, we use the product
$\widetilde G=V_0\times\prod_{i=1}^\ell G_i$ with its
orthogonal product metric, including the Euclidean metric
on $V_0$. The quotient map is
\begin{equation}\label{quot}
 \Pi_A\bigl(x_0,(x_i,z_i)_{i=1}^\ell\bigr)
 =\left(x_0+\sum_{i=1}^\ell x_i,\sum_{i=1}^\ell\lambda_i z_i\right).
\end{equation}
By the bracket identities and \eqref{gprod}, the map
$\Pi_A:\widetilde G\to G$ is a surjective homomorphism with
central kernel, as in \cite[Section~7.4]{Zha23}. Its horizontal
differential is an isometric identification of the first
layers. In particular,
\begin{equation}\label{push}
 \begin{gathered}
 |\widetilde\nabla(f\circ\Pi_A)|=|\grad f|\circ\Pi_A,\qquad
 \widetilde L(f\circ\Pi_A)=(Lf)\circ\Pi_A,\\
 \widetilde P_t(f\circ\Pi_A)=(P_tf)\circ\Pi_A,\qquad
 (\Pi_A)_\#\widetilde\mu_t=\mu_t ,
 \end{gathered}
\end{equation}
where tildes denote quantities on $\widetilde G$. For the
semigroup and measure identities we use
\cite[Lemma~3]{Zha23}: the differential of $\Pi_A$ intertwines
the horizontal fields, including those of the Euclidean
factor. The heat kernel representation extends the semigroup
identity to bounded Borel functions.

The control metrics are complete and the local slope of a
smooth function is the norm of its horizontal gradient.
Consequently, for the orthogonal product metric and product
semigroup we may use the tensorization results in
\cite[Section~3]{BGS26} for first-power and quadratic gradient
estimates and reverse Poincar\'e inequalities. The maximum
of the factor coefficients is admissible on $\widetilde G$
and, by \eqref{push}, on $G$.
For $f\in C_c^\infty(G)$, the lift $f\circ\Pi_A$ is bounded
and smooth with bounded horizontal derivatives but need not
have compact support. We use Lemma~\ref{lcut} to justify this
extension.

\subsection{Heat kernel and invariance properties}

The quotient map \eqref{quot} also determines the heat kernel.
For the estimates below it is useful to first reduce to the
identity and unit time. From \eqref{gprod}, the left and
right-invariant horizontal gradients of smooth functions satisfy
\begin{equation}\label{lr}
 \grad f=\nabla_x f+\tfrac12J_{\nabla_z f}x,\qquad
 \rgrad f=\nabla_x f-\tfrac12J_{\nabla_z f}x.
\end{equation}
These vector fields have zero divergence with respect to
$dg$. The reduction to the identity at unit time rests on
left invariance and homogeneity: if
$\delta_r(x,z)=(rx,r^2z)$ and $L_g(h)=gh$, then
\begin{equation}\label{sym}
 \begin{gathered}
 P_t(f\circ L_g)=(P_tf)\circ L_g,\qquad
 P_t(f\circ\delta_r)=(P_{r^2t}f)\circ\delta_r,\\
 |\grad(f\circ\delta_r)|=r|\grad f|\circ\delta_r,\qquad
 p_t(x,z)=t^{-d/2-m}p_1(x/\sqrt t,z/t).
 \end{gathered}
\end{equation}
These identities follow from left invariance and the degree-one
homogeneity of the horizontal fields. In particular, the
optimal coefficients in \eqref{opgr} and \eqref{opt0} are
determined by $t=1$.

At the identity, the left and right-invariant fields agree, and
the right-invariant fields commute with the sub-Laplacian. Thus
for compactly supported smooth $f$,
\begin{equation}\label{left}
 \grad P_tf(e)=\int\rgrad f\,d\mu_t
 =\int\grad f\,d\mu_t-\int(\grad-\rgrad)f\,d\mu_t .
\end{equation}
By \eqref{lr}, the difference $(\grad-\rgrad)f$ in
\eqref{left} involves only central derivatives.

For time one we write $q=p_1$ and $\mu=\mu_1=q\,dg$,
with the group specified when needed. On a normalized block,
$d=2n$. By the H-type heat kernel formula in \cite[Section~2]{Eld10}
(at time $1/2$ in the convention $e^{tL}$), the Fourier
transform in $z$ is
\begin{equation}\label{qfour}
 \widehat q(x,\lambda)
 =(4\pi)^{-n}
 \left(\frac{s}{\sinh(s/2)}\right)^n
 \exp\left(-\frac{s}{4}\coth\frac{s}{2}\,|x|^2\right),
 \qquad s=|\lambda|.
\end{equation}
Here $\widehat f(\lambda)=\int e^{-i\langle\lambda,z\rangle}
f(z)\,dz$. The kernel $q$ in \eqref{qfour} is radial in $x$
and in $z$. On every generalized H-type group, the horizontal
marginal of $\mu_t$ is $N(0,tI)$, since $L/2$ acts on functions
of $x$ alone as $\Delta_x/2$. Let $g_k$ be the standard
Gaussian density on $\R^k$ (with $g_0=1$).
At time one the conditional central density at fixed $x$ is
\begin{equation}\label{rhod}
 \rho_x^G(z)=p_1^G(x,z)/g_d(x).
\end{equation}
On a normalized block, write $\rho_x$ for $\rho_x^G$.

Using \eqref{push}, we obtain the central Fourier transform
of the heat kernel on $G$ at time one:
\begin{equation}\label{pcf}
 \widehat p_1^G(x,\lambda)=g_{d_0}(x_0)
     \prod_{i=1}^{\ell}\widehat p_1^{G_i}(x_i,\lambda_i\lambda),
\end{equation}
where $x=x_0+\sum_i x_i$ and $g_{d_0}$ is the density of the
Euclidean factor in \eqref{quot}.
The identity follows from the product measure and the weighted
sum of the central coordinates, and holds for every $x$ by
smoothness and rapid decay of the kernels.
Together with \eqref{qfour}, it shows that the kernel is radial in
each horizontal spectral coordinate and in $z$. Dividing \eqref{pcf}
by its value at $\lambda=0$, we see that for each fixed $x$ the
conditional density $\rho_x^G$ in \eqref{rhod} is the convolution
of the conditional laws on $G_i$ scaled by $\lambda_i$.

\subsection{Form domains and approximation}

The calculations to follow use integration by parts on
compactly supported smooth functions. We verify that the form
$\E_t^0$ in \eqref{form0} is closable and that the estimates
extend from the test functions to the stated domains.

\begin{lemma}\label{lform}
Let $G$ be a finite-dimensional Carnot group and $t>0$.
The horizontal form $\E_t^0$ on $C_c^\infty(G)$ is closable on
$L^2(\mu_t)$. Its closure is a symmetric Dirichlet form containing
$1$ in its domain with zero energy.
Variance and entropy inequalities on $C_c^\infty(G)$ pass to
$\D(\E_t)$ with the same constants.
\end{lemma}

\begin{proof}
Integrating by parts with respect to the positive smooth
density $p_t$, we obtain, for every left-invariant horizontal
field $X_j$,
\[
 \int(X_j f)h\,d\mu_t
 =-\int f\bigl(X_jh+hX_j\log p_t\bigr)\,d\mu_t ,
 \qquad f,h\in C_c^\infty(G).
\]
Thus the domain of the adjoint of each $X_j$ is dense,
and the horizontal differential is closable. The Markov
property follows from the chain rule for smooth normal
contractions and closedness. To approximate the constant $1$,
we choose $\chi\in C_c^\infty(G)$ with $0\le\chi\le1$, equal
to one near $e$, and set $\chi_R=\chi\circ\delta_{1/R}$. Then
$|\grad\chi_R|\lesssim R^{-1}$ and, since $\mu_t$ is a probability
measure, $\chi_R\to1$ in the form norm.

If $f_k\to f$ in that norm, then the energies and variances converge,
whereas $f_k^2\to f^2$ in $L^1(\mu_t)$. By lower semicontinuity of the integral of $h\log h$ and
continuity of $\mu_t(h)\log\mu_t(h)$, we also have
$\Ent_{\mu_t}(f^2)\le\liminf_k\Ent_{\mu_t}(f_k^2)$.
This proves the claimed extension of both inequalities.
\end{proof}

\begin{lemma}\label{lcut}
An $L^1$ or a quadratic gradient estimate on $C_c^\infty(G)$
extends with the same constant to $C_b^\infty(G)$, allowing an
infinite right-hand side. A reverse Poincar\'e estimate on
$C_c^\infty(G)$ extends to bounded Borel functions.
\end{lemma}

\begin{proof}
For bounded smooth $f$, we approximate by $f_R=\chi_R f$,
recalling the cutoff $\chi_R$ from the proof of Lemma~\ref{lform}.
At each point and time for which $P_t(|\grad f|^p)<\infty$,
with $p=1$ or $2$, the product rule and dominated convergence
imply
\[
 P_t(|\grad f_R|^p)\longrightarrow P_t(|\grad f|^p).
\]
The derivatives of the cutoffs are uniformly bounded for
$R\ge1$. By \cite[Section~3]{Fol75}, the heat kernel on
Carnot groups and its invariant derivatives decrease rapidly
at infinity; the same holds for right-invariant derivatives
by inversion, and in the Euclidean case by the Gaussian
formula. Thus differentiation under the integral yields
$\grad P_tf_R\to\grad P_tf$.
For $P_t(|\grad f|^p)=\infty$, there is nothing to prove.

For bounded Borel $f$, local mollification, cutoffs, and a
diagonal argument yield uniformly bounded $C_c^\infty$
approximations converging almost everywhere. By integrability
of the kernels of $P_t$ and $\grad P_t$, the corresponding
semigroup averages, second moments, and gradients converge.
Passing to the limit proves the reverse inequality.
\end{proof}

\section{Horizontal gradient estimates}\label{sblk}

We construct two matrix representations of the gradient,
using Clifford projections on a normalized H-type group
and commutators on the product in \eqref{quot}. In view of
\eqref{sym} it suffices to work at $e$ and unit time. With
$q$ and $\mu$ as in Section~\ref{spre}, we seek an identity
\begin{equation}\label{mat}
 \grad P_1 f(e)=\int B\,\widetilde\nabla F\,d\widetilde\mu,
 \qquad F=f\circ\Pi_A,\quad
 \widetilde\mu=\widetilde\mu_1 .
\end{equation}
For a representation on $G$ itself, we omit the tildes and
the quotient map. By \eqref{push},
$\int|\widetilde\nabla F|^j\,d\widetilde\mu
=P_1(|\grad f|^j)(e)$ for $j=1,2$. Taking norms in
\eqref{mat} controls the first-power constant. To bound the
quadratic constant we pair with a unit vector $v$ and apply
Cauchy--Schwarz:
\[
 |\langle v,\grad P_1 f(e)\rangle|^2
 \le\left(\int|B^*v|^2\,d\widetilde\mu\right)
     P_1(|\grad f|^2)(e).
\]
Consequently the optimal constants in \eqref{opgr} satisfy
\begin{equation}\label{bcs}
 K_1(G)\le\operatorname*{ess\,sup}\|B\|_{\op},
 \qquad
 C_2(G)\le\left\|\int BB^*\,d\widetilde\mu\right\|_{\op}.
\end{equation}
The operator norm in \eqref{bcs}, rather than the trace,
avoids a factor of the horizontal dimension.

\subsection{Representation by Clifford projections}

On a normalized H-type group with $d>m+1$, we seek a matrix
$B$ as in \eqref{mat} using three orthogonal projections.
For $x\ne0$, define
\begin{equation}\label{proj}
 R=\frac{x\otimes x}{|x|^2},\qquad
 T=\frac{1}{|x|^2}\sum_{\alpha=1}^m
    (J_\alpha x)\otimes(J_\alpha x),\qquad S=I-R-T.
\end{equation}
The complementary projection $S$ will cancel the divergence
of the matrix relating the gradients in \eqref{lr}.

\begin{proposition}\label{ptra}
On a normalized H-type group with $d>m+1$, the representation
\eqref{mat} holds on $G$ with
\begin{equation}\label{bmat}
 B=R-T+\left(1+\frac{2m}{d-m-1}\right)S,
\end{equation}
where $R,T,S$ are as in \eqref{proj}. In particular,
\eqref{dup1} and \eqref{dup2} hold.
\end{proposition}

\begin{proof}
By \eqref{orth}, the matrices $R,T,S$ in \eqref{proj}
are orthogonal projections with
ranks $1,m,\delta:=d-m-1$, respectively. Because $T$ depends only on $x$, its row-wise horizontal
divergence coincides with its Euclidean divergence.
Writing $v=J_\alpha x$, we have $v\cdot x=0$,
$\operatorname{div}v=0$, and $J_\alpha v=-x$. It follows that
\[
 \sum_j\partial_{x_j}(|x|^{-2}v_kv_j)=-|x|^{-2}x_k.
\]
Summing over $\alpha$ and differentiating $R$, we find
\begin{equation}\label{div1}
 \operatorname{div}_H T=-m\frac{x}{|x|^2},\qquad
 \operatorname{div}_H R=(d-1)\frac{x}{|x|^2},\qquad
 \operatorname{div}_H S=-\delta\frac{x}{|x|^2}.
\end{equation}
The projection $T$ in \eqref{proj} occurs in
\cite[Lemma~3.15]{Eld10}. By radiality and \eqref{lr},
$S\grad q=0$ and $(I-2T)\grad q=\rgrad q$.
Hence we may add a multiple of $S$ without changing the
action on $\grad q$. By \eqref{div1}, the matrix
$B$ in \eqref{bmat} satisfies
\begin{equation}\label{bdiv}
 B=I-2T+\frac{2m}{\delta}S,\qquad
 \operatorname{div}_H B=0,\qquad B\grad q=\rgrad q.
\end{equation}
The divergence identity in \eqref{bdiv} extends across
$x=0$: on the boundary $|x|=\varepsilon$, the normal
component of $B-I$ vanishes because $(B-I)x=0$.
The matrix $B-I$ is locally bounded and $\operatorname{div}_H I=0$,
so passage to the limit in the divergence theorem establishes
the identity in the sense of distributions. Hence, for
$f\in C_c^\infty(G)$, integration by parts leads to
\[
 \int B\grad f\,q\,dg
 =-\int f\rgrad q\,dg
 =\int\rgrad f\,d\mu
 =\grad P_1f(e),
\]
using \eqref{left}. This proves the representation without an
additional zeroth-order term.

On the ranges of $R,T,S$ in \eqref{proj}, the eigenvalues
of $B$ in \eqref{bmat} are $1,-1$, and $1+2m/\delta$.
In particular, $\|B\|_{\op}=1+2m/\delta$.
Since $q$ is radial in $x$, the quadratic estimate reduces
to averaging over horizontal spheres. The averages of
$R,T,S$ are $I/d,mI/d,\delta I/d$, respectively, because
$T$ is the sum of the conjugates of $R$ by the orthogonal
$J_\alpha$. Thus
\[
 \int BB^*\,d\mu
 =\frac{m+1+\delta(1+2m/\delta)^2}{d}\,I
 =\left(1+\frac{4m(d-1)}{d\delta}\right)I .
\]
Together with \eqref{bcs}, the two norm computations prove
\eqref{dup1} and \eqref{dup2}.
\end{proof}

For $d>m+1$, the Clifford dimension table \eqref{cdim} implies
\begin{equation}\label{delta}
 d-m-1\ge d/8,\qquad \frac{2m}{d-m-1}\le12.
\end{equation}
For the second bound in \eqref{delta}, among
$m\in\{2,4,5,6,8\}$ the ratio attains its maximum at
$(d,m)=(8,6)$.
For $m\ge9$ we have $r_m>2m+1$; for $m=1,3,7$ in the
noncritical case $d\ge2(m+1)$. The same cases prove the first
bound. By \eqref{dup1} and \eqref{delta}, $K_1(G)\le13$ and
$K_1(G)-1\le16m/d$ in this case.
For $d=m+1$, the three constants in \eqref{Kstar} are finite
by \cite[Theorem~2.4]{Eld10}; rescaling the time variable
does not change them.
Since $m/d\ge1/2$ for these three groups, on every normalized
block $G_i$ in \eqref{quot} we have
\[
 K_1(G_i)\le K_*,\qquad K_1(G_i)-1\lesssim m/d_i .
\]
In the Euclidean factor the gradient commutes with the heat
semigroup, so the coefficient is $1$. We now apply the
tensorization and projection results of Section~\ref{spre},
using Lemma~\ref{lcut} for the lifted functions, to infer
\begin{equation}\label{kall}
 K_1(G)\le K_*,\qquad K_1(G)-1\lesssim m/d_{\min}.
\end{equation}
This proves \eqref{ge1} and the upper bound for $K_1(G)-1$
in \eqref{spec}.

\subsection{Conditional central laws and a weighted Fisher identity}\label{scond}

The commutator representation in the next subsection requires
a bound for the Fisher integral with weight $|x|^2$ on a
normalized block. We derive it from a weighted Fisher identity
and an estimate for the entropy of the conditional central law.
The same factorization of this law will also yield the
sharp vertical derivative estimate \eqref{vert}.

On a normalized block of dimensions $(2n,m)$, we use
$\rho_x$ from \eqref{rhod} and the radial variable $\theta=|x|^2$.
Dividing \eqref{qfour} by its value at $\lambda=0$, with
$s=|\lambda|$ as before, we find
\begin{equation}\label{char}
 \widehat\rho_x(\lambda)=
 \left(\frac{s/2}{\sinh(s/2)}\right)^n
 \exp\left[-\frac{\theta}{4}
             \left(s\coth(s/2)-2\right)\right].
\end{equation}
Applying the expansions in
\cite[(4.36.1), (4.36.3)]{DLMF} to \eqref{char}, with
$\omega_k=2\pi k$, we obtain the product formula
\begin{equation}\label{prod}
 \widehat\rho_x(\lambda)
 =\prod_{k=1}^{\infty}
     \left(1+\frac{s^2}{\omega_k^2}\right)^{-n}
   \exp\left[\theta
       \left(\frac{\omega_k^2}{\omega_k^2+s^2}-1\right)\right].
\end{equation}

The factors in \eqref{prod} are Laplace transforms at $s^2$.
We introduce mutually independent gamma variables $\gamma_k$
of shape $n$ and rate $1$, Poisson variables $N_k$ of mean
$\theta$, and exponential variables $E_{k,j}$ of rate $1$.
Then the random variable
\begin{equation}\label{time}
 T_\theta=\sum_{k\ge1}\frac{\gamma_k+\sum_{j=1}^{N_k}E_{k,j}}{\omega_k^2}
\end{equation}
is almost surely positive and finite because
$\mathbb E T_\theta=(n+\theta)\sum_{k\ge1}\omega_k^{-2}<\infty$.
If $\xi$ is a standard Gaussian vector in $\R^m$ independent
of $T_\theta$, taking the Laplace transform of the gamma and
compound Poisson summands shows that $\sqrt{2T_\theta}\,\xi$
has characteristic function \eqref{prod}. Its density is
therefore $\rho_x$; the mixture holds for the full central law.

The differential entropy of $\rho_x$ depends only on $\theta$,
by radiality. We write
\begin{equation}\label{hdef}
 \mathfrak h(\theta)=-\int_{\R^m}\rho_x\log\rho_x\,dz .
\end{equation}
We claim that
\begin{equation}\label{entbd}
 0\le \mathfrak h(\theta)-h_0\le\frac m2\left(\frac{\theta}{n}+2\right),
 \qquad h_0=\frac m2\log\frac{4\pi\mathrm e\,n}{\omega_1^2}-\frac m2 .
\end{equation}
The density $\rho_x$ in \eqref{rhod} has covariance
$2\mathbb E T_\theta I_m$, by \eqref{time}. By concavity of
entropy under mixing and the Gaussian maximum entropy inequality,
\begin{equation}\label{emix}
 \frac m2\,\mathbb E\log(4\pi\mathrm e\,T_\theta)
 \le \mathfrak h(\theta)
 \le\frac m2\log(4\pi\mathrm e\,\mathbb E T_\theta).
\end{equation}
One may also use convexity and nonnegativity of relative
entropy with respect to the Gaussian of covariance
$2\mathbb E T_\theta I_m$. Both entropy bounds are finite:
$\mathbb E T_\theta<\infty$ and $T_\theta\ge\gamma_1/\omega_1^2$
ensure $\mathbb E|\log T_\theta|<\infty$.
As $\gamma_1$ is a sum of $n$ independent exponentials of mean
one, concavity of $\log$ shows that
\[
 \mathbb E\log\gamma_1\ge\log n+\int_0^\infty\log v\,e^{-v}\,dv
 \ge\log n-1.
\]
The integral over $(0,1)$ is at least $-1$ and its tail
is nonnegative, so the left side of \eqref{emix} is at
least $h_0$. Using $\sum_{k\ge1}k^{-2}\le2$, we also have
$\mathbb E T_\theta\le2(n+\theta)/\omega_1^2$. The upper
bound in \eqref{emix} thus implies
\[
 \mathfrak h(\theta)-h_0
 \le\frac m2\bigl(1+\log 2+\log(1+\theta/n)\bigr)
 \le\frac m2(2+\theta/n).
\]
This establishes \eqref{entbd}.

To relate the mixture to the horizontal gradient, we
express the weighted Fisher integral in terms of
$\mathfrak h$ from \eqref{hdef}. At unit time the unweighted
identity is due to Baudoin and Bonnefont
\cite[Proposition~2.6 and its proof]{BB16}; the weight
$|x|^2$ introduces the additional covariance term.

\begin{lemma}\label{lfish}
On every normalized H-type group with dimensions $(d,m)$,
with $Q,q,\mu$ as above, we have
\begin{equation}\label{funit}
 \int|\grad\log q|^2\,d\mu=Q,
\end{equation}
and
\begin{equation}\label{fish}
 \begin{aligned}
 \int |x|^2|\grad\log q|^2\,d\mu
 &=d(Q+2)+2\operatorname{Cov}_{\mu}
                 \bigl(|x|^2,\mathfrak h(|x|^2)\bigr)\\
 &\le d^2+6md+2d+4m .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathscr D=x\cdot\nabla_x+2z\cdot\nabla_z$ be the generator
of homogeneous dilations. Differentiating the scaling law
\eqref{sym} at time one yields
\[
 Lq=-Qq-\mathscr D q
    =-\operatorname{div}_{x,z}\bigl((x,2z)q\bigr).
\]
We claim that, for nonnegative $w\in C_c^\infty(G)$,
\begin{equation}\label{wfi}
 \mu(w|\grad\log q|^2)
  =Q\mu(w)+\mu\bigl((Lw-\mathscr D w)\log q\bigr).
\end{equation}
Pairing the two expressions for $Lq$ with $w(1+\log q)$,
we integrate by parts in two ways. For the sub-Laplacian,
the identity $(1+\log q)\grad q=\grad(q\log q)$ leads to
$-\mu(w|\grad\log q|^2)+\mu((Lw)\log q)$.
Integration by parts with the dilation field produces
$\mu((\mathscr D w)\log q)-Q\mu(w)$ because
$\operatorname{div}\mathscr D=Q$. Equating the results
establishes \eqref{wfi}.

To use \eqref{wfi} for $w=1$ and $w=\theta$, we multiply
by the homogeneous cutoffs of Lemma~\ref{lform}, chosen
with $0\le\chi_R\uparrow1$. The limit is justified by the
weighted Fisher integrability in \cite[Lemma~2.4]{BB16},
rapid kernel decay, and the fixed-group Gaussian bounds
of \cite{VSC92,Eld09}:
$|\log q(x,z)|\lesssim_G1+|x|^2+|z|$, while
$L(\chi_Rw)$ and $\mathscr D(\chi_Rw)$ have uniform polynomial
bounds and converge to $Lw$ and $\mathscr D w$.
These qualitative bounds do not enter the numerical constants.
The choice $w=1$ recovers the known identity \eqref{funit}.
For $w=\theta$ we have $L\theta=2d$, $\mathscr D\theta=2\theta$,
and $\mu(\theta)=d$, so \eqref{wfi} becomes
\[
 \int\theta|\grad\log q|^2\,d\mu
 =Qd-2\operatorname{Cov}_\mu(\theta,\log q).
\]
By \eqref{rhod}, $q(x,z)=g_d(x)\rho_x(z)$.
Under the standard Gaussian marginal $g_d$,
$\mu(\theta)=d$, $\Var_{\mu}(\theta)=2d$,
and by \eqref{hdef} the conditional mean of $\log\rho_x(z)$
equals $-\mathfrak h(\theta)$. Thus
$\operatorname{Cov}_\mu(\theta,\log q)
=-d-\operatorname{Cov}_\mu(\theta,\mathfrak h(\theta))$,
proving the identity in \eqref{fish}.

It remains to bound the covariance in \eqref{fish}.
Using \eqref{entbd} and $\mu(\theta^2)=d(d+2)$, we have
\begin{align*}
 \operatorname{Cov}_\mu(\theta,\mathfrak h(\theta))
 &=\mu\bigl((\theta-d)(\mathfrak h(\theta)-h_0)\bigr)\\
 &\le\frac m2\,\mu\bigl(\theta(\theta/n+2)\bigr)
 =2m(d+1).
\end{align*}
Substituting this covariance bound into \eqref{fish}, we
obtain the asserted upper estimate.
\end{proof}

\subsection{Representation by commutators on the product}

We now construct the matrix $B$ in \eqref{mat} on $\widetilde G$
by combining the positive spectral factors. In this subsection
we write
\begin{equation}\label{score}
 \tau=\Tr(A^2),\qquad a=\widetilde\nabla\log\widetilde p_1 .
\end{equation}
The commutators account for the trace $\tau$, and the weighted
Fisher estimate \eqref{fish} controls the averaged matrix in
\eqref{bcs}. This yields the dependence on the stable rank $d_A$
in \eqref{deff}, which is not obtained by tensorizing the
individual quadratic bounds.

\begin{proposition}\label{pquad}
Let $G$ be a generalized H-type group, with
$\widetilde G,\Pi_A$ and the horizontal identification as in
\eqref{quot}--\eqref{push}. For $f\in C_c^\infty(G)$ and
$F=f\circ\Pi_A$, the representation \eqref{mat} holds with
\begin{equation}\label{bcom}
 B=I+\frac{2m}{\tau}A^2+
       \frac2{\tau}\sum_{\alpha=1}^m
         (J_\alpha x)\otimes(J_\alpha a),
\end{equation}
with $\tau$ and $a$ as in \eqref{score}. In particular,
\begin{equation}\label{quni}
 C_2(G)\le1+28\frac m{d_A}-4\left(\frac m{d_A}\right)^2
 \le\frac{359}{16}<23.
\end{equation}
\end{proposition}

\begin{proof}
The Clifford relations in \eqref{clrel} imply the following
identity for the horizontal fields $X_v$ and central fields
$Z_\alpha$:
\begin{equation}\label{comm}
 \sum_{j=1}^d[X_{e_j},X_{J_\alpha e_j}]=\tau Z_\alpha .
\end{equation}
Indeed, the $u_\beta$ component of
$\sum_j[e_j,J_\alpha e_j]$ is
$\sum_j\langle J_\beta e_j,J_\alpha e_j\rangle
=\tau\delta_{\alpha\beta}$. Here $J_\alpha$ acts on the original
$V$, not as a normalized operator on a factor of $\widetilde G$.
Since the differential of $\Pi_A$ intertwines the horizontal
fields, the lifted sum of commutators applied to $F$ is
$\tau(Z_\alpha f)\circ\Pi_A$. The trace $\tau$ in \eqref{score}
therefore enters every central derivative in the same way.

We integrate the lifted commutator identity \eqref{comm}
against $(J_\alpha x)\,d\widetilde\mu$ on the product to obtain
\[
 \tau\int (J_\alpha x)(Z_\alpha f)\circ\Pi_A\,d\widetilde\mu
 =-2\int A^2\widetilde\nabla F\,d\widetilde\mu
  +2\int (J_\alpha x)
    \langle J_\alpha\widetilde\nabla F,a\rangle\,d\widetilde\mu .
\]
The term involving $A^2$ follows from
$\widetilde X_u(J_\alpha x)=J_\alpha u$ and $J_\alpha^2=-A^2$.
The other term arises from differentiation of $\widetilde p_1$,
with $a$ as in \eqref{score}.
The lifted function $F$ may fail to have compact support,
but its horizontal derivatives are bounded pullbacks of
those of $f$. In view of the rapid decay of the product
kernel and its derivatives, homogeneous cutoffs justify the
integration by parts. Substitution of the commutator
integrals into \eqref{left}, via \eqref{lr} and \eqref{push},
establishes \eqref{mat} with $B$ as in \eqref{bcom}.

For each positive spectral block $V_i$ in \eqref{quot},
let $a_i=\nabla_{H,i}\log p_1^{G_i}$ denote the $V_i$ component
of $a$ in \eqref{score}. We set
\begin{equation}\label{ifmom}
 I_i=\int_{G_i}|a_i|^2\,d\mu_1^{G_i}=d_i+2m,\qquad
 F_i=\int_{G_i}|x_i|^2|a_i|^2\,d\mu_1^{G_i}.
\end{equation}
By Lemma~\ref{lfish}, the quantities in \eqref{ifmom} satisfy
$F_i\le7d_i^2$ and $I_i\le3d_i$, since $d_i\ge m+1$. Independence of the factors and
$\int|x_i|^2\,d\mu_1^{G_i}=d_i$ imply
\begin{equation}\label{efish}
 \begin{aligned}
 M_i&:=\int_{\widetilde G}|x_i|^2|Aa|^2\,d\widetilde\mu
      =\lambda_i^2 F_i
        +d_i\sum_{j\ne i,\ j\ge1}\lambda_j^2 I_j\\
 &\le7d_i\sum_{j\ge1}\lambda_j^2 d_j=7d_i\tau .
 \end{aligned}
\end{equation}
Since $|Ax|^2=\sum_i\lambda_i^2|x_i|^2$, all the second
moments needed to expand the square of $B$ are finite.

Let
\begin{equation}\label{wdef}
 W=\sum_\alpha(J_\alpha x)\otimes(J_\alpha a).
\end{equation}
Integration by parts shows that
$\int x\otimes a\,d\widetilde\mu=-I$, whence
$\int W\,d\widetilde\mu=-mA^2$. By \eqref{orth},
$WW^*=|Aa|^2\sum_\alpha(J_\alpha x)\otimes(J_\alpha x)$.
Writing $B$ in \eqref{bcom} as
$B=I+2(W-\int W\,d\widetilde\mu)/\tau$ with $W$ in
\eqref{wdef}, we deduce
\begin{equation}\label{bavg}
 \int BB^*\,d\widetilde\mu
 =I-\frac{4m^2}{\tau^2}A^4+
 \frac4{\tau^2}\int |Aa|^2
           \sum_\alpha(J_\alpha x)\otimes(J_\alpha x)
           \,d\widetilde\mu .
\end{equation}
The remaining task in \eqref{bavg} is to estimate
$\int WW^*\,d\widetilde\mu$. The product kernel is radial in
each $x_i$, and by \eqref{lr} so is
$|a_i|^2=|\nabla_{x_i}\log p_1^{G_i}|^2+
 |x_i|^2|\nabla_{z_i}\log p_1^{G_i}|^2/4$.
Thus $|Aa|^2$ is radial in each horizontal block. Averaging
over the product of horizontal spheres eliminates all
off-diagonal blocks. On $V_i$, the matrix integral
$\int WW^*\,d\widetilde\mu$ equals
$(m\lambda_i^2/d_i)M_i I_{V_i}$, with $M_i$ as in
\eqref{efish}, by the orthogonality of the
normalized $J_\alpha$ on that block; it is zero on $\ker A$.
By \eqref{bcs} and \eqref{efish}, writing
$s_i=m\lambda_i^2/\tau$, we obtain
\[
 C_2(G)\le
 \max\left\{1,\max_{i\ge1}\left(1-4s_i^2+
             \frac{4m\lambda_i^2}{d_i\tau^2}M_i\right)\right\}
 \le1+28\frac m{d_A}-4\left(\frac m{d_A}\right)^2 .
\]
The coefficient $1$ accounts for a possible Euclidean block.
Since $s_i\le m/d_A\le m/r_m\le7/8$ and $28s-4s^2$
increases on $[0,7/8]$, the right-hand side is at most
$1+28(7/8)-4(7/8)^2=359/16$, as asserted in \eqref{quni}.
\end{proof}

For the matrix $B$ in Proposition~\ref{pquad}, when $A=I$
there is a single factor. Hence \eqref{bavg} reduces to
\begin{equation}\label{comav}
 \int BB^*\,d\mu
 =\left(1-\frac{4m^2}{d^2}
       +\frac{4m}{d^3}\int |x|^2|\grad\log q|^2\,d\mu\right)I .
\end{equation}
Combining \eqref{comav} with \eqref{fish} yields the
additional upper bound
\begin{equation}\label{qall}
 C_2(G)\le1-\frac{4m^2}{d^2}
    +\frac{4m}{d^3}(d^2+6md+2d+4m).
\end{equation}

By Lemma~\ref{lcut} and \eqref{sym}, the bounds
\eqref{kall} and \eqref{quni} entail \eqref{ge1} and
\eqref{ge2} in Theorem~\ref{tgrad}. We can now turn to
the functional inequalities and to the optimal constants.

\section{Optimal constants and central derivatives}\label{stra}

We use the horizontal estimates of Section~\ref{sblk} and the
conditional law from Section~\ref{scond} to complete the
remaining assertions about the heat kernel measure. For the optimal reverse Poincar\'e coefficient
we use tensorization, whereas the lower bounds for the
forward constants require test functions on $G$ itself. The central derivative estimate follows from the
exponential factor of the conditional law.

\subsection{Functional inequalities}

The forward inequalities follow from the gradient estimates
by interpolation, and the sharp reverse Poincar\'e bound
from the normalized factors.

\begin{proof}[Completion of the proof of Theorem~\ref{tgrad}]
We use the entropy interpolation argument of
\cite[Section~6]{BBBC08} with generator $L/2$. For a bounded smooth function $f$
with bounded horizontal gradient
and $\Phi$ as in Corollary~\ref{cfunc},
the diffusion chain rule yields
\begin{equation}\label{intrp}
 P_t(\Phi(f))-\Phi(P_tf)
 =\frac12\int_0^t P_s\bigl(
 \Phi''(P_{t-s}f)|\grad P_{t-s}f|^2\bigr)\,ds .
\end{equation}
To justify \eqref{intrp}, one differentiates
$P_s(\Phi(P_{t-s}f))$ on compact subintervals of $(0,t)$
and passes to the endpoints. The first-power bound
\eqref{int1}, weighted Cauchy--Schwarz, and concavity of
$1/\Phi''$ imply, for $u>0$,
\begin{align*}
 \Phi''(P_uf)|\grad P_uf|^2
 &\le K^2\Phi''(P_uf)\,
 P_u(\Phi''(f)|\grad f|^2)P_u(1/\Phi''(f))\\
 &\le K^2P_u(\Phi''(f)|\grad f|^2).
\end{align*}
Inserting this bound in \eqref{intrp} proves \eqref{phi}
with $K$ in place of $K_*$. For the logarithmic Sobolev
case we apply it to $h=f^2+\epsilon$ with $\Phi(v)=v\log v$.
Since $|\grad h|^2/h\le4|\grad f|^2$, the right side is
at most $2K^2tP_t(|\grad f|^2)$. Passage to the limit as
$\epsilon\downarrow0$ proves the logarithmic Sobolev inequality. For the Poincar\'e inequality we instead take
$\Phi(v)=v^2$ in \eqref{intrp}:
\begin{equation}\label{varid}
 P_t(f^2)-(P_tf)^2
 =\int_0^tP_s(|\grad P_{t-s}f|^2)\,ds.
\end{equation}
By \eqref{varid}, a quadratic gradient estimate with
coefficient $C_2$ implies a Poincar\'e inequality with
coefficient $C_2t$. We extend the resulting inequalities to
$\D(\E_t)$ by Lemma~\ref{lform}. With the coefficients in
\eqref{ge1} and \eqref{ge2}, these are precisely \eqref{lsi}
and \eqref{poin}; for the optimal coefficients in \eqref{opgr},
we have
\begin{equation}\label{optup}
 C_P(G)\le C_2(G)\le K_1(G)^2,\qquad
 C_{\mathrm{LS}}(G)\le K_1(G)^2 .
\end{equation}
For the logarithmic Sobolev coefficient we used the
first-power bound in the weighted Cauchy--Schwarz argument;
for the Poincar\'e coefficient the quadratic bound suffices.
This completes the proof of the functional inequalities.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cfunc}]
For (i), it suffices to combine \eqref{ge1} and \eqref{ge2}
with Jensen's inequality.

For part (ii), we use the sharp reverse Poincar\'e inequality
of Baudoin and Bonnefont~\cite[Corollary~2.7]{BB16}.
On a normalized block with dimensions $(d,m)$ their optimal
coefficient for $e^{tL}$ is $(d+2m)/(2d)$.
In the time convention of \eqref{heat}, their result reads
\begin{equation}\label{rnorm}
 |\grad P_tf|^2\le
 \frac{1+2m/d}{t}\bigl(P_t(f^2)-(P_tf)^2\bigr).
\end{equation}
The Euclidean coefficient is $1$. Applying the tensorization
and projection results from Section~\ref{spre} to \eqref{rnorm},
we infer that $1+2m/d_{\min}\le c_m$ is admissible on $G$.
By Lemma~\ref{lcut}, the assertion includes bounded Borel functions.

Recall from \eqref{cdim} and \eqref{crit} that
$m/r_m\le7/8$, with equality when $m=7$.
For every prescribed $m$, a normalized irreducible module
with $d=r_m$ belongs to the class and attains the optimal
coefficient in \eqref{rnorm}. Hence $c_m$ and its universal
maximum $11/4$ are both optimal in the senses stated in
Corollary~\ref{cfunc}.

We have already derived (iii) from \eqref{intrp}. For (iv)
we use the Herbst argument with \eqref{lsi}.
For bounded $F\in\D(\E_t)$ with $|\grad F|\le1$, the closed-form
chain rule permits $e^{uF/2}$ as a test function. If
$\psi(u)=\log\mu_t(e^{uF})-u\mu_t(F)$, then
\[
 u\psi'(u)-\psi(u)
 =\frac{\Ent_{\mu_t}(e^{uF})}{\mu_t(e^{uF})}
 \le \frac{K_*^2t}{2}u^2.
\]
Integrating $(\psi(u)/u)'$ for $u>0$ and applying the same
argument to $-F$, we have $\psi(u)\le K_*^2tu^2/2$ for
all real $u$. Truncation preserves the gradient bound and
converges in $L^2(\mu_t)$, so Fatou's lemma extends the
estimate to unbounded $F$. The claimed concentration inequality
\eqref{conc} follows by optimizing the exponential Markov bound.
\end{proof}

The heat kernel measure $\mu_t$ is not invariant under $P_s$. The entropy and concentration conclusions here
concern each fixed heat kernel measure; they are not assertions
of hypercontractivity on $L^p(\mu_t)$ for $P_s$.

\subsection{The sharp order of the forward constants}

We now quantify the excess over the Gaussian value $1$
of each optimal forward constant. The lower bounds use one
polynomial test function which incorporates the trace and
the largest eigenvalue of $A$.

\begin{proof}[Proof of Theorem~\ref{topt}]
To prove the lower bounds, we choose a unit vector $e_0$
in the eigenspace of $\lambda_*$. With $J_\alpha$ as in
\eqref{orth}, we define
\begin{equation}\label{testv}
 v_\alpha=\lambda_*^{-1}J_\alpha e_0,\qquad
 a_\alpha(x)=\langle v_\alpha,x\rangle.
\end{equation}
By \eqref{orth} and the invariance of the eigenspaces of $A$,
the vectors $v_\alpha$ in \eqref{testv} form an orthonormal
family perpendicular to $e_0$ in its eigenspace.
For $\sigma\in\R$, we use the test function
\begin{equation}\label{test}
 f_\sigma(x,z)=\langle e_0,x\rangle
       +\frac{2\sigma}{\lambda_*}
         \sum_{\alpha=1}^m z_\alpha a_\alpha(x).
\end{equation}
Unlike the polynomial used for one central direction in
\cite[Proposition~4.1]{Eld10}, the correction in \eqref{test}
uses all $m$ directions. Their contributions to $Lf_\sigma$
add with the same sign, while their squared gradient contributions
are controlled by orthogonality.

Indeed, by \eqref{lr} and the Clifford relation,
\[
 L(z_\alpha a_\alpha(x))
 =\langle J_\alpha x,v_\alpha\rangle
 =\lambda_*\langle e_0,x\rangle.
\]
Hence $Lf_\sigma=2m\sigma\langle e_0,x\rangle$
and $L^2f_\sigma=0$. Since $P_t=e^{tL/2}$, at unit time we have
\begin{equation}\label{test1}
 \grad P_1f_\sigma(e)=(1+m\sigma)e_0.
\end{equation}
The heat convolution acts on these polynomials by the terminating
generator expansion, justified by the rapid decay of the heat
kernel and its derivatives.

To compute $\E_1(f_\sigma,f_\sigma)$, we use the Gaussian
horizontal marginal, together with $L(z_\alpha^2)=|Ax|^2/2$
and $L^2(z_\alpha^2)=\Tr(A^2)$. The moment identities are
\begin{equation}\label{tmom}
 \mu(a_\alpha^2)=1,\qquad
 \mu(|Ax|^2a_\alpha^2)=\Tr(A^2)+2\lambda_*^2,\qquad
 \mu(z_\alpha^2)=\Tr(A^2)/8.
\end{equation}
The central evenness of $p_1(x,z)$, by \eqref{pcf},
eliminates the odd terms in the energy. From \eqref{lr},
we calculate the horizontal gradient of $f_\sigma$ in
\eqref{test}:
\[
 \grad f_\sigma
 =e_0+\frac{2\sigma}{\lambda_*}\sum_\alpha z_\alpha v_\alpha
      +\frac{\sigma}{\lambda_*}\sum_\alpha a_\alpha(x)J_\alpha x .
\]
By skew-adjointness, the cross term between $e_0$ and
the last sum is $-2\sigma\sum_\alpha a_\alpha(x)^2$.
On the other hand, \eqref{orth} yields the squared norm
$|Ax|^2\sum_\alpha a_\alpha^2$ of
$\sum_\alpha a_\alpha(x)J_\alpha x$. In terms of the moments
in \eqref{tmom} and $b_A$ from \eqref{deff}, this leads to
\begin{align}
 \E_1(f_\sigma,f_\sigma)
 &=1-2m\sigma
   +\frac{4\sigma^2}{\lambda_*^2}\mu(|z|^2)
   +\frac{\sigma^2}{\lambda_*^2}
      \sum_\alpha\mu(|Ax|^2a_\alpha^2)\notag\\
 &=1-2m\sigma+m b_A\sigma^2 .\label{test2}
\end{align}
The polynomials $f_\sigma$ in \eqref{test} and their horizontal
derivatives have finite moments of every order. Approximating
$f_\sigma$ by homogeneous cutoffs, we obtain convergence in the
heat kernel form norm and, by rapid decay of the differentiated
heat kernel, convergence of $\grad P_1f_\sigma(e)$. Hence these
polynomials may be used to bound the optimal coefficients in
\eqref{opgr} and \eqref{opt0}.

Combining the semigroup gradient in \eqref{test1} with
the energy in \eqref{test2}, we deduce
\[
 C_2(G)\ge
 \frac{(1+m\sigma)^2}{1-2m\sigma+m b_A\sigma^2}.
\]
Choosing $\sigma=2/(b_A+m)$, we conclude that
$C_2(G)\ge(b_A+3m)/(b_A-m)$. With $C_2(G)\le K_1(G)^2$
from \eqref{optup}, this is \eqref{glo}.

For the functional constants we use that $\mu(f_\sigma)=0$.
The cross term in the variance is odd in $z$, so
$\Var_{\mu}(f_\sigma)\ge\mu(\langle e_0,x\rangle^2)=1$.
For $\sigma=1/b_A$ we therefore obtain
\[
 C_P(G)\ge\frac{1}{1-m/b_A}=\frac{b_A}{b_A-m}.
\]
By linearizing the logarithmic Sobolev inequality in
\eqref{opt0} at $1$, we obtain $C_{\mathrm{LS}}(G)\ge C_P(G)$.
Indeed, for bounded mean-zero $g\in\D(\E_t)$, we apply
the inequality to $1+\epsilon g$ and use the expansion
$\Ent_{\mu_t}((1+\epsilon g)^2)=2\epsilon^2\Var_{\mu_t}(g)+o(\epsilon^2)$.
Since $1\in\D(\E_t)$ by Lemma~\ref{lform}, the test is
admissible; form-norm approximation extends the assertion
to all $g\in\D(\E_t)$. This proves
\eqref{flo}.

The lower bounds are of order $m/d_A$ for the excesses
of all four constants above $1$, since
$d_A\ge m+1$, $b_A=\frac32d_A+2$ and $K_1(G)\le K_*$.
The upper bounds follow directly from the two representations:
\eqref{kall} controls $K_1(G)-1$ by $m/d_{\min}$,
and \eqref{quni} is the desired stronger quadratic upper bound.
Together with \eqref{optup} these prove \eqref{cup},
\eqref{eff} and \eqref{spec}. The explicit normalized bounds \eqref{dup1} and \eqref{dup2}
were obtained in Proposition~\ref{ptra}.

For $A=I$, recall that $d_{\min}=d_A=d$. In this case
\eqref{eff} and \eqref{spec} reduce to \eqref{asym},
which completes the proof.
\end{proof}

For $A=I$, $d=2n$, and $m=1$, the lower bound in \eqref{glo}
yields $K_1(G)\ge\sqrt{(3n+5)/(3n+1)}$, in agreement with
Eldredge~\cite[Proposition~4.1]{Eld10}. The simultaneous use of the $m$
central coordinates in \eqref{test} is essential to the factor $m$
for general Clifford modules.

The comparison \eqref{asym} holds with $d_A$ in place of
$d$ when $A$ has only one distinct positive eigenvalue, possibly
with a Euclidean factor. Indeed, the four optimal forward constants
are unchanged by adding a Euclidean direct factor:
tensorization (see Section~\ref{spre}) and the product
formulas for entropy and variance yield the upper bounds.
For the reverse comparison we use tests independent of the
Euclidean coordinate, approximated by cutoffs as in
Lemma~\ref{lcut}. To illustrate the distinction between $d$ and $d_A$, for a
fixed $m$ we use the central quotient \eqref{quot} with
one irreducible block of eigenvalue $1$ and $k$ copies
of eigenvalue $1/k$ ($k\ge2$).
Then $d=(1+k)r_m$ tends to infinity but
$d_A=r_m(1+1/k)$ stays bounded. Even without a Euclidean factor, the constants in \eqref{opgr}
and \eqref{opt0} need not converge to $1$ as $d\to\infty$.
To distinguish $d_A$ from $d_{\min}$, we instead take
the same blocks with the common second eigenvalue $1/2$. Then $d_A=r_m(1+k/4)\to\infty$ and
$d_{\min}=r_m$ is fixed. By \eqref{eff}, $C_2(G)-1$ and
$C_P(G)-1$ tend to zero, although \eqref{spec} does not
establish convergence for $K_1(G)-1$ and $C_{\mathrm{LS}}(G)-1$.

\subsection{The vertical logarithmic derivative}

We return to the product formula \eqref{prod} for the
characteristic function of the conditional density $\rho_x$. One of its convolution factors has
a radial exponential density, from which we derive both
the upper bound for $|\nabla_z\log p_t|$ and its sharpness.

Recall that $d=2n$ on a normalized block and
$\omega_k=2\pi k$ in \eqref{prod}. Since $n\ge(m+1)/2$,
we split $\gamma_1$ in \eqref{time} into independent gamma
summands of shapes $(m+1)/2$ and $n-(m+1)/2$, interpreting
the second as the zero random variable if $n=(m+1)/2$.
The Gaussian mixture associated with the first summand,
scaled by $\omega_1^{-2}$, has density $k_{\omega_1}$,
where for $b>0$ we write
\begin{equation}\label{kexp}
 k_b(z)=c_{m,b}e^{-b|z|},\qquad
 \widehat k_b(\lambda)
 =\left(1+\frac{|\lambda|^2}{b^2}\right)^{-(m+1)/2},
\end{equation}
with $c_{m,b}$ chosen so that $k_b$ has integral one. Indeed, for $b=\omega_1$ the density integral
is proportional to
$\int_0^\infty s^{-1/2}e^{-s-\omega_1^2|z|^2/(4s)}\,ds
 =\sqrt{\pi}e^{-\omega_1|z|}$
(see \cite[(10.32.10), (10.39.2)]{DLMF}); the Fourier
formula follows from the gamma Laplace transform and scaling
in $b$. The remaining independent mixture has law $\nu_x$,
so
\begin{equation}\label{conv}
 \rho_x=k_{\omega_1}*\nu_x .
\end{equation}
Since $k_{\omega_1}$ in \eqref{kexp} satisfies
$k_{\omega_1}(z)\le e^{\omega_1|z-w|}k_{\omega_1}(w)$, the ratio bound
holds for $\rho_x$ by \eqref{conv}.

For each unit central vector $u$ and $|\beta|<\omega_1$, the
moment generating function is, by \eqref{time} with
$\theta$ as in Section~\ref{scond},
\begin{equation}\label{mgf}
 \int e^{\beta\langle u,z\rangle}\rho_x(z)\,dz
 =\mathbb E e^{\beta^2 T_\theta}
 =\prod_{k\ge1}
 \left(1-\frac{\beta^2}{\omega_k^2}\right)^{-n}
 \exp\left(\theta\frac{\beta^2}{\omega_k^2-\beta^2}\right).
\end{equation}
The product in \eqref{mgf} is finite because the logarithms
of its factors are $O(k^{-2})$.
For $|\beta|\ge \omega_1$, the moment is already infinite for the gamma
summand $\gamma_1/\omega_1^2$.

\begin{proof}[Proof of Theorem~\ref{tvert}]
Under the quotient map \eqref{quot}, the conditional central
law at fixed $x$ and time one is, by \eqref{pcf}, the law of
$\sum_i\lambda_i Y_i$, where the $Y_i$ are independent with
normalized conditional densities $\rho_{x_i}$.
Applying \eqref{conv} to the factor with $\lambda_i=\lambda_*$,
we obtain
\begin{equation}\label{cvgen}
 \rho_x^G=k_{\beta_1}*\nu,
\end{equation}
where $k_{\beta_1}$ is as in \eqref{kexp} and
$\nu$ is a radial probability measure depending on $x$.
The convolution in \eqref{cvgen} proves \eqref{vrat} at
time one with coefficient $\beta_1$. By smoothness and
positivity, $|\nabla_z\log p_1(x,z)|\le\beta_1$.
Independence, scaling, and \eqref{mgf} identify $|\beta|<\beta_1$
as the exact range of finite conditional exponential moments.
In particular $\int e^{\beta\langle u,y\rangle}\,d\nu(y)<\infty$
for $|\beta|<\beta_1$.

For the decay rate we first use the triangle inequality
in \eqref{cvgen} to see that, for every $z$,
\[
 \rho_x^G(z)\ge c_{m,\beta_1}e^{-\beta_1|z|}
                         \int e^{-\beta_1|y|}\,d\nu(y).
\]
For the upper bound, let $0<\beta<\beta_1$ and $z\ne0$, and
write $u=z/|z|$. Since
$\beta_1|z-y|\ge\beta\langle u,z-y\rangle$,
\[
 \rho_x^G(z)\le c_{m,\beta_1}e^{-\beta|z|}
                          \int e^{\beta\langle u,y\rangle}\,d\nu(y).
\]
The moment $\int e^{\beta\langle u,y\rangle}\,d\nu(y)$
is finite by \eqref{mgf} and independent of $u$ by radiality.
Letting $|z|\to\infty$ and then $\beta\uparrow\beta_1$, we deduce
$-\log p_1(x,z)/|z|\to\beta_1$ because the horizontal marginal is
a positive constant for fixed $x$. If the supremum of
$|\nabla_z\log p_1(x,z)|$ were less than $\beta_1$, integrating the
derivative along any ray from $z=0$ would contradict this limit.
We have proved the uniform derivative bound, the exact
supremum for each $x$, and the moment threshold at time one.
The scaling law \eqref{sym} extends the assertions
\eqref{vert} and \eqref{vmom} to every $t>0$.
\end{proof}

\section{Dimension-free Riesz transforms}\label{srz}

For $p>2$, the quadratic gradient estimate \eqref{ge2}
allows us to use the criterion of Chen, Duong, Li, and
Yan~\cite{CDLY26}. We first adapt their argument to complete
sub-Riemannian manifolds. Combining this criterion with the
known bounds for $1<p\le2$ will complete \eqref{rie}.

\subsection{A criterion for sub-Riemannian manifolds}

We formulate the criterion in terms of the nonnegative
self-adjoint operator associated with the horizontal energy.
Let $M$ be a connected smooth sub-Riemannian manifold without
boundary, with smooth bracket-generating horizontal bundle
$\mathcal H$, positive smooth measure $\mu$, and complete control
distance. We denote by $D$ the closure in $L^2(\mu)$ of the
horizontal differential on $C_c^\infty(M)$ and by
$\mathcal L=D^*D$ the Friedrichs operator. We use
\begin{equation}\label{rsem}
 H_t=e^{-t\mathcal L},\qquad S=\mathcal L^{1/2},\qquad
 Q_t=e^{-tS},\qquad \mathcal R=DS^{-1}.
\end{equation}
The Riesz transform $\mathcal R$ in \eqref{rsem} is defined
by the polar decomposition $D=\mathcal R S$, with
$\mathcal R=0$ on $\ker S$. We use the fiber norm on horizontal
covectors.

\begin{proposition}\label{priez}
Suppose that for some $C_0\ge1$,
\begin{equation}\label{assum}
 |D H_tf|^2\le C_0 H_t(|Df|^2),
 \qquad t>0,\quad f\in C_c^\infty(M),
\end{equation}
almost everywhere on $M$. Then $\mathcal R$ extends to a bounded
operator from $L^p(M,\mu)$ to $L^p(M,\mu;\mathcal H^*)$ for every
$2<p<\infty$, with norm depending only on $p$ and $C_0$.
\end{proposition}

\begin{proof}
We follow the proof in \cite[Sections~2--3]{CDLY26} and
verify the differential identities for $D$ and the
hypotheses of the scalar Poisson estimates. The energy form
$\|Du\|_2^2$ is strongly local and Markovian; moreover
$\D(D)=\D(S)$ and $\|Du\|_2=\|Su\|_2$.
By hypoellipticity and subordination, the semigroups $H_t$
and $Q_t$ have positive symmetric kernels of mass at most
one. Conservativity is unnecessary. Thus the scalar maximal
inequalities and the Poisson square function estimate
\begin{equation}\label{sqf}
 \left\|\left(\int_0^\infty|tS Q_tf|^2\,\frac{dt}{t}\right)^{1/2}
       \right\|_p\lesssim_p\|f\|_p,\qquad 1<p<\infty,
\end{equation}
follow from the symmetric diffusion semigroup theory of
Stein~\cite{SteLP70}; see also Xu~\cite{Xu25}.

\smallskip
\noindent\emph{Poisson gradient bounds.}
The form core and $L^1$ contractivity extend \eqref{assum} to
$\D(D)$: the gradient converges in $L^2$ under form approximation,
and the squares on both sides converge in $L^1$.
As in the proof of \cite[Lemma~2.1]{CDLY26}, the
variance identity for $H_t$ in \eqref{rsem} is
\begin{equation}\label{rvar}
 H_t(|f|^2)-|H_tf|^2
 =2\int_0^t H_s(|D H_{t-s}f|^2)\,ds .
\end{equation}
The justification of \eqref{rvar} is unchanged for $D$:
one differentiates its pairing with a compactly supported
test function, using $D(uv)=uDv+vDu$ on bounded form-domain
functions. We first work with bounded $L^2$ data on compact
subintervals of $(0,t)$ and then use strong $L^2$ continuity
and approximation. Substitution of \eqref{assum} for
$H_{t-s}f$ in \eqref{rvar} leads to
\begin{equation}\label{rbnd}
 t|DH_tf|^2\le (C_0/2) H_t(|f|^2).
\end{equation}
The subordination formula is
\begin{equation}\label{subor}
 Q_t=\int_0^\infty H_s\eta_t(s)\,ds,\qquad
 \eta_t(s)=\frac{t}{2\sqrt\pi\,s^{3/2}}e^{-t^2/(4s)} .
\end{equation}
In the subordination formula \eqref{subor} we estimate
$DQ_tu$ by Jensen's inequality and \eqref{assum}, and
$DQ_tf$ by weighted Cauchy--Schwarz and \eqref{rbnd}.
Since $\int_0^\infty s^{-1}\eta_t(s)\,ds=2/t^2$, these
arguments yield
\begin{equation}\label{pg}
 |DQ_tu|^2\le C_0 Q_t(|Du|^2),\qquad
 t^2|DQ_tf|^2\le C_0 Q_t(|f|^2)
\end{equation}
for $u\in\D(D)$ and $f\in L^2$, respectively.
Closedness of $D$ and $\|DH_s\|_{2\to2}\lesssim s^{-1/2}$
justify applying $D$ under the integral in \eqref{subor}.
Thus the first estimate of \eqref{pg} uses the gradient
of the initial function, whereas the second requires only
the initial function itself.

For the horizontal analogue of \cite[(2.6)]{CDLY26}, let
$1<r\le2$ and let $w=(w_i)$ be a finite family in
$L^2\cap L^r$. We use the form chain rule for
$\Phi_\varepsilon(v)=(|v|^2+\varepsilon^2)^{r/2}-\varepsilon^r$.
Its Hessian is bounded below by
$r(r-1)(|v|^2+\varepsilon^2)^{r/2-1}I$.
Integrating the dissipation of $\int\Phi_\varepsilon(H_s w)\,d\mu$
over $s$ and passing to the limit as $\varepsilon\downarrow0$,
we obtain
\[
 \int_0^\infty\int |H_sw|^{r-2}
       \sum_i|DH_sw_i|^2\,d\mu\,ds
 \lesssim_r\||w|\|_r^r .
\]
On the common zero set the gradients vanish by locality.
For fixed $\varepsilon>0$ the Hessian of $\Phi_\varepsilon$
is bounded, so the form chain rule extends the dissipation
argument from bounded data; contractivity controls the
initial integral. Factoring out $(\sup_s|H_sw|)^{2-r}$,
we apply H\"older's inequality and the scalar maximal
inequality, using $\sup_s|H_sw|\le\sup_s H_s|w|$, to obtain
\[
 \left\|\left(\int_0^\infty\sum_i|DH_sw_i|^2\,ds\right)^{1/2}\right\|_r
 \lesssim_r\||w|\|_r.
\]
For $r=2$ this follows also from the energy identity. Using \eqref{subor}
and $t^2\int_0^\infty\eta_t(s)^2\,ds=1/\pi$, we obtain
\begin{equation}\label{wvec}
 \left\|\left(\sum_i|t_i DQ_{t_i}w_i|^2\right)^{1/2}\right\|_r
 \lesssim_r\left\|\left(\sum_i|w_i|^2\right)^{1/2}\right\|_r
\end{equation}
for arbitrary positive times $t_i$. The constant in \eqref{wvec} is independent of the number
of components and the horizontal dimension.

\smallskip
\noindent\emph{Rellich identity and Poisson averaging.}
For $p\ge4$, $w\ge0$ in $L^2\cap L^\infty$,
$f\in L^2\cap L^p$, and $t>0$, we set
\begin{equation}\label{relv}
 \omega=Q_tw,\qquad
 u(s)=\int_s^{s+t}Q_vf\,dv,\qquad v(s)=(Q_s-Q_{s+t})f.
\end{equation}
By spectral calculus, the functions $u,v$ in \eqref{relv}
satisfy $u'=-v$ and $v'=-\mathcal L u$. Moreover, contractivity and \eqref{pg} bound $\omega$
and $D\omega$. The product rule for bounded form-domain
functions, followed by truncation, shows that multiplication
by $\omega$ preserves the form domain. We may therefore
use $\omega v(s)$ as a test function.
Integrating by parts as in \cite[Section~2.3]{CDLY26}
yields the horizontal form identity
\begin{equation}\label{dif}
 \frac12\frac{d}{ds}\int\omega(|Du(s)|^2-|v(s)|^2)\,d\mu
 =\operatorname{Re}\int\overline{v(s)}
          \langle D\omega,Du(s)\rangle\,d\mu .
\end{equation}
On compact subintervals of $s>0$, spectral calculus
justifies the derivatives in the requisite domains.
As $s\downarrow0$, $v(s)\to(I-Q_t)f$ and
$Du(s)\to\mathcal R(I-Q_t)f$ in $L^2$; both tend to zero
as $s\to\infty$. Integrating \eqref{dif} in $s$ and passing
to the endpoints, as justified below, yields the horizontal
form of \cite[(2.9)]{CDLY26}:
\begin{equation}\label{relid}
 \begin{aligned}
 \int\omega|\mathcal R(I-Q_t)f|^2\,d\mu
 &=\int\omega|(I-Q_t)f|^2\,d\mu\\
 &\quad-2\operatorname{Re}\int_0^\infty\int
       \overline{v(s)}\langle D\omega,Du(s)\rangle\,d\mu\,ds .
 \end{aligned}
\end{equation}
For the dyadic summation in
\cite[Section~2.4, (2.10)--(2.16)]{CDLY26}, we take
$r=(p/2)'$, $t_i=2^i$, and finitely many nonnegative
weights $w_i\in L^2\cap L^\infty\cap L^r$. Symmetry and the scalar maximal
inequality suffice to estimate the term
$\int Q_{t_i}w_i|(I-Q_{t_i})f|^2\,d\mu$ in \eqref{relid}.
For the integral involving $v(s)$ and $Du(s)$ in \eqref{relid},
we make the change of variables $s=at_i$ and set
$\ell=\log(1+1/a)$.
By \eqref{pg}, the factor
$\max_i|\int_{at_i}^{(a+1)t_i}DQ_vf\,dv|$ has $L^p$ norm
at most $C_{p,C_0}\ell\|f\|_p$.
The scalar factor $((Q_{at_i}-Q_{(a+1)t_i})f)_i$ has
$L^p(\ell^2)$ norm at most $C_p\sqrt{\ell(1+\ell)}\|f\|_p$,
by \eqref{sqf} and the overlap of these intervals in logarithmic
time. Finally, by \eqref{wvec},
$\|(\sum_i|t_iDQ_{t_i}w_i|^2)^{1/2}\|_r
\le C_r\|\sum_iw_i\|_r$. These are the analogues of
\cite[(2.13)--(2.15)]{CDLY26}. Since $\int_0^\infty\ell^{3/2}(1+\ell)^{1/2}\,da$
converges, these estimates also justify integration of
\eqref{dif} at both time endpoints. The duality argument
of \cite[(2.16)]{CDLY26} now yields
\begin{equation}\label{dyad}
 \left\|\sup_{i\in\mathbb Z}Q_{2^i}
       (|\mathcal R(I-Q_{2^i})f|^2)\right\|_{p/2}
 \lesssim_{p,C_0}\|f\|_p^2 .
\end{equation}
\smallskip
\noindent\emph{Recovery of the gradient.}
The proof of \cite[Lemma~3.1]{CDLY26} uses only the
sub-Markov kernel property, symmetry, the semigroup law,
the scalar maximal inequality, the comparison
$Q_bh\le(b/a)Q_ah$ for $h\ge0$ and $b\ge a>0$,
and the $L^q$ limits at zero and infinity.
Here the comparison follows from $\eta_b\le(b/a)\eta_a$
in \eqref{subor}.
Bracket generation and connectedness identify $\ker\mathcal L$
with the square-integrable constants: vanishing horizontal weak
derivatives imply vanishing distributional brackets and hence all
weak derivatives vanish locally.
In finite measure the constant belongs to $\D(D)$, as one sees
by compactly supported control-distance cutoffs with horizontal
gradient bounded by $C/n$, approximated in the form norm by
local mollification. Such cutoffs exist since the complete,
locally compact control length space is proper. Thus the fixed-point projection $\mathsf P$ is zero in
infinite measure and is averaging in finite measure.
The $L^q$ limits for $q\ge2$ follow from spectral convergence
in $L^2$, bounded approximation, and contractivity.
We may therefore apply \cite[Lemma~3.1]{CDLY26} with
$K>1$ and $0\le F\in L^q$:
\begin{equation}\label{scal}
 \|F\|_q\lesssim_{q,K}
 \left\|\sup_i Q_{2^i}(F\ind_{\{F>KQ_{2^i}F\}})\right\|_q
 +\|\mathsf P F\|_q.
\end{equation}

For $u\in\D(D)$ with $Du,Su\in L^p$, we use \eqref{scal}
with $F=|Du|^2$, $q=p/2$, and $K=4C_0$. By \eqref{pg},
$|DQ_{2^i}u|^2\le C_0 Q_{2^i}F$, so on
$\{F>KQ_{2^i}F\}$,
\[
 |Du|\le2|Du-DQ_{2^i}u|
       =2|\mathcal R(I-Q_{2^i})Su|.
\]
We can now bound the supremum term in \eqref{scal} by
\eqref{dyad} applied to $Su$. The projection term is zero
in infinite measure. In finite measure, $\|Du\|_2=\|Su\|_2$
and H\"older's inequality imply
$\|\mathsf PF\|_{p/2}\le\|Su\|_p^2$. This proves
$\|Du\|_p\lesssim_{p,C_0}\|Su\|_p$ on the stated domain.

As in \cite[Section~3.3]{CDLY26}, for $f\in C_c^\infty(M)$
and $a>0$ we set $u_a=\int_0^aQ_sf\,ds$. From the spectral
theorem we have $u_a\in\D(D)$, $Su_a=(I-Q_a)f$, and
$Du_a=\mathcal R(I-Q_a)f$. The energy bound $|DQ_sf|^2\le C_0Q_s(|Df|^2)$
in \eqref{pg} implies $\|D Q_sf\|_p\le\sqrt{C_0}\|Df\|_p$, uniformly
as $s\downarrow0$. Hence $Du_a\in L^p$ and
$\|\mathcal R(I-Q_a)f\|_p\lesssim_{p,C_0}\|f\|_p$.
Letting $a\to\infty$, we use $\mathcal R\mathsf P=0$,
spectral convergence in $L^2$, and Fatou's lemma to
establish the bound for $p\ge4$. By density and interpolation
with the $L^2$ contraction we obtain the full range $p>2$.
Applying the real estimates to the real and imaginary parts
extends them to complex functions at the cost of at most
an absolute factor. This proves the criterion.
\end{proof}

\subsection{Application to generalized H-type groups}

We now combine the criterion for $p>2$ with the known
weak-type $(1,1)$ estimates, and pass to the lower bound
by duality.

\begin{proof}[Proof of Theorem~\ref{tRie}]
With Haar measure on $G$, the operator $\mathcal L_G$
in \eqref{rdef} has heat semigroup $H_t=P_{2t}$. The
control metric is complete, the horizontal fields are
bracket generating, and by \eqref{ge2} the hypothesis
\eqref{assum} holds with $C_0=23$. By Proposition~\ref{priez} we have the upper bound in
\eqref{rie} for $p>2$.

For real $L^p$ functions with $1<p\le2$ one can invoke
\cite[Corollary~1.3]{MWZ26} or the differential criterion in
\cite[Theorem~5.1]{CJLL26}. For complex functions the
hypotheses of \cite[Corollary~6.1 and Section~6.2]{BHV26}
hold: $D$ is closed, $H_t$ is sub-Markovian,
$\D(D)=\D(\mathcal L_G^{1/2})$ with
$\|Du\|_2=\|\mathcal L_G^{1/2}u\|_2$, and locality for
the real and imaginary parts ensures $\ind_{\{u=0\}}Du=0$.
The weak-type $(1,1)$ coefficient is therefore at most $2$.
Interpolation with the $L^2$ isometry establishes the
uniform strong bounds for $1<p\le2$.

It remains to prove the lower bound. The connected group $G$ has
infinite Haar measure, so $\ker\mathcal L_G=\{0\}$ on $L^2(G)$.
Hence the polar decomposition satisfies
$\mathcal R_G^*\mathcal R_G=I$ there. For $f,h\in C_c^\infty(G)$,
\[
 |\langle f,h\rangle|
 =|\langle\mathcal R_G f,\mathcal R_G h\rangle|
 \le N_{p'}\|\mathcal R_Gf\|_{L^p(G;\mathcal H^*)}
            \|h\|_{L^{p'}(G)} .
\]
Taking the supremum over $h$ in the unit ball of $L^{p'}(G)$
by density proves the lower bound in \eqref{rie}, and hence
the two-sided estimate.
\end{proof}

\section*{Acknowledgements}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgements}
S.-C. Mao is supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367). Y. Zhang has received funding from
the European Research Council under the European Union's Horizon 2020
research and innovation programme (grant agreement GEOSUB, No.~945655).

\bigskip
\noindent\textbf{Competing interests.}
The authors declare no competing interests.

\bigskip
\noindent\textbf{Data availability.}
No datasets were generated or analyzed in this study.

\bigskip
\noindent\textbf{AI declaration.}
The authors used AI tools to assist with the preliminary investigation and manuscript revision. 

\phantomsection

\medskip
\mbox{}\\
Sheng-Chen Mao\\
School of Mathematics and Statistics \\
Lanzhou University \\
No. 222 Tianshui South Road \\
Lanzhou 730000, P.R. China \\
Email: maoshengchen@lzu.edu.cn \quad or \quad maosci@163.com

\mbox{}\\
Ye Zhang (\textit{Corresponding author})\\
SISSA  \\
via Bonomea, 265 \\
34136 Trieste, Italy \\
Email: yezhang@sissa.it \quad or \quad zhangye0217@gmail.com
\end{document}